\documentclass[a4paper,11pt]{article}
\usepackage[top=24mm,bottom=26mm,left=23mm,right=23mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\newcommand{\entry}[3]{\par\begingroup\leftskip=#1em\noindent\llap{#2\enspace}#3\par\endgroup}
\newcommand{\follow}[2]{\par\begingroup\leftskip=#1em\noindent#2\par\endgroup}
\newcommand{\Needspace}[1]{\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\relax\newpage\fi}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,57,81}
\definecolor{linkink}{RGB}{20,85,118}
\usepackage[unicode,colorlinks=true,urlcolor=linkink,citecolor=linkink,linkcolor=ink]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Nontrivial common zeros of a quadratic and a cubic form in at least 14 variables over the 5-adic numbers},pdfsubject={The Artin-type bound for a quadratic and a cubic form over Q5}}
\input{glyphtounicode}\pdfgentounicode=1
\newcommand{\Heading}[1]{\Needspace{6\baselineskip}\section*{\color{ink}#1}}
\newcommand{\Subheading}[1]{\Needspace{4\baselineskip}\subsection*{#1}}
\usepackage[T1]{fontenc}
\usepackage{lmodern}

\begin{document}
\fontsize{10.95pt}{14.6pt}\selectfont
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
\begin{center}
{\color{ink}\LARGE\bfseries Nontrivial common zeros of a quadratic and a cubic form in at least 14 variables over the 5-adic numbers\par}
\medskip{\large Siyuan Li\par}\smallskip{\small Research manuscript\par}
\end{center}

\begingroup\small \textbf{Abstract.}\quad{}We prove that in $n \ge 14$ variables any quadratic form and any cubic form over the field of 5-adic numbers $\mathbb{Q}_5$ have a nontrivial common zero. This establishes the local Artin-type conjecture for a quadratic and a cubic form at the prime $p = 5$, with the predicted threshold $2^2 + 3^2 + 1 = 14$. We impose no conditions on diagonality, rank, smoothness or the complete intersection property. The proof has two parts. First, for systems in fourteen variables we introduce a wide reduction relation that allows elimination by a linear form with coefficients in $\mathbb{Q}_5$. We prove a subsequence lemma for integer sequences and an interlacing law for lattice sections of codimension $1$. For systems with only the trivial zero, these give a termination theorem for minimization on the weight polyhedron $P_{14}$. Thus an integral system in fourteen variables assumed to have only the trivial zero admits an integral representative satisfying three height bounds modulo $5$. Second, we work entirely over the field $\mathbb{F}_5$ of five elements. By considering the possible ranks of the quadratic form, we prove that every such reduced system has a nonsingular zero, at which the Jacobian has rank $2$. In the crucial low-rank cases, we avoid slicing arguments that require a large residue field. Instead we establish a lemma on generalized translated cones and their identification with norm forms from a cubic extension, an isotropic line lemma and a sum-of-squares obstruction over $\mathbb{F}_5^2$. Hensel lifting in two variables and invertible linear back-substitution complete the proof. Apart from a few classical results in number theory, the proof is self-contained. It uses no numerical computation or exhaustive computer search.\par\endgroup

\Needspace{6\baselineskip}
\Heading{1. Introduction and main theorem}

Let $p$ be a prime and let $\mathbb{Q}_p$ be the field of $p$-adic numbers. In his conjecture on homogeneous equations over $p$-adic fields, Artin proposed that $\mathbb{Q}_p$ has the $C_2$ property, i.e., that every form of degree $d$ in $n > d^2$ variables has a nontrivial zero. S.~Lang and J.~T.~Tate record this conjecture on p.~x of the preface to Artin's collected papers \hyperlink{ref1}{[1]}. The Artin-type conjecture for systems asserts that if $F_1, \dots, F_r \in \mathbb{Q}_p[X_1, \dots, X_n]$ are forms of degrees $d_1, \dots, d_r$, respectively, and $n > \sum_{i=1}^r d_i^2$, then $F_1 = \dots = F_r = 0$ has a nonzero solution in $\mathbb{Q}_p^n$ (see Zahid \hyperlink{ref14}{[14, p.~2441, eq.~(5)]}). Although Terjanian \hyperlink{ref11}{[11]} disproved the single-form conjecture in general, the predicted bounds hold for degrees two and three. Hasse \hyperlink{ref4}{[4]} proved that five variables suffice for a quadratic form. For a cubic form, Dem'yanov \hyperlink{ref2}{[2]} proved that ten variables suffice in residue characteristic different from $3$ (in particular, over $\mathbb{Q}_5$). Lewis \hyperlink{ref5}{[5]} and Springer \hyperlink{ref9}{[9]} established the result for all primes. For a quadratic and a cubic form, the sum-of-squares threshold is $2^2 + 3^2 + 1 = 14$.

For a quadratic and a cubic form, Zahid \hyperlink{ref15}{[15]} (Theorem~1 on p.~1 of the author's preprint arXiv:1001.1055v1) proved that if the residue field has size $q > 293$, then the system has a nontrivial zero over the $p$-adic field whenever $n \ge 14$. Dumke \hyperlink{ref3}{[3]} (Theorem~2 in the introduction to his thesis, printed p.~3, PDF p.~10, with proof in Chapter~4) proved the result for $q > 37$ and residue characteristic at least $13$, both conditions being required, when $n \ge 14$. Over $\mathbb{Q}_p$ these conditions amount to $p \ge 41$. Neither result covers $\mathbb{Q}_5$. We cite these two works for context only and do not use their minimization results for mixed systems.

Our main result settles the common zero problem over $\mathbb{Q}_5$ for every pair consisting of a quadratic and a cubic form in $n \ge 14$ variables. We regard the zero polynomial as a form of any prescribed degree.

\Needspace{4\baselineskip}\textbf{Theorem 1.1 (Main theorem).}\quad{}Let $n \ge 14$ be an integer and let $Q, C \in \mathbb{Q}_5[X_1, \dots, X_n]$ be a quadratic and a cubic form, respectively, in $n$ variables. Either or both may be identically zero. Then there is a nonzero vector $x \in \mathbb{Q}_5^n$ such that
\[
Q(x) = C(x) = 0.
\]

\textbf{Outline of the proof.}\quad{}We first restrict the system to the first $14$ variables by setting $X_{15} = \dots = X_n = 0$. Suppose for a contradiction that the resulting system in fourteen variables has only the trivial zero. If either form vanishes identically, the theorem on zeros of quadratic forms in five variables or that on cubic forms in ten variables over $\mathbb{Q}_5$ gives an immediate contradiction. After clearing denominators, we obtain an integral system $(F, G)$ in fourteen variables. In Section~2 we allow the linear form used in elimination to have coefficients in $\mathbb{Q}_5$. Under our assumption that the system has only the trivial zero, we prove that minimization with respect to this wide reduction relation terminates on the weight polyhedron $P_{14}$ (Theorem~2.3). A finite sequence of invertible transformations and linear eliminations therefore yields a $(\frac{19}{6}, \frac{9}{4})$-reduced integral representative $(F^*, G^*)$. Its reduction modulo $5$, denoted by $(f, g)$, satisfies three height bounds (Proposition~2.4). First, $h(g) \ge 3$. Second, for every linear form $l$ we have $h(f - lg) \ge 4$. Finally, $h(f, g) \ge 6$. Section~3 establishes the algebraic and arithmetic lemmas we need over $\mathbb{F}_5$. We classify totally singular cubic forms by their essential variables, prove the existence of nonsingular zeros outside a hyperplane and study the vanishing of quadratic forms on quadrics and of cubic forms on an elliptic quadric. For polynomials with irreducible binary cubic leading part we prove a lemma on generalized translated cones and ternary norm forms, treating both concurrent and nonconcurrent triples of conjugate lines. We also prove the isotropic line lemma and the sum-of-squares obstruction over $\mathbb{F}_5^2$. Section~4 treats all possible ranks $r = \operatorname{rank}(g)$ of the quadratic form. We consider the elliptic case $r = 4$ and, for $r \ge 5$, the cases $f_2 \equiv 0$ and $r_2 \ge 6, r_2 = 3, r_2 = 4, r_2 = 5$ that arise after elimination. We show that $(f, g)$ has a nonzero common zero at which the Jacobian has rank $2$, with coordinates in $\mathbb{F}_5$ (Theorem~4.1). Section~5 gives a self-contained proof of Hensel lifting in two variables. Without any further hypotheses, it lifts the nonsingular $\mathbb{F}_5$-zero to a nonzero solution for $(F^*, G^*)$ over $\mathbb{Z}_5$. Back-substitution through the finite sequence of invertible matrices and extension by zero coordinates then yield a nontrivial common zero of the original system over $\mathbb{Q}_5$.

\textbf{Classical results used.}\quad{}Apart from elementary linear algebra and the basic theory of finite field extensions and unique factorization domains, we invoke only the following standard results.
\entry{1.5}{1.}{\textbf{Quadratic forms in five variables.} We need only the sufficiency of $5$ variables. Over $\mathbb{Q}_5$, every quadratic form in five variables has a nontrivial zero (Hasse \hyperlink{ref4}{[4]}).}
\entry{1.5}{2.}{\textbf{Cubic forms in ten variables.} We need only the sufficiency of $10$ variables. Over $\mathbb{Q}_5$, every cubic form in ten variables has a nontrivial zero. Dem'yanov \hyperlink{ref2}{[2]} proved this in residue characteristic different from $3$, which covers $\mathbb{Q}_5$. For the result at all primes see Lewis \hyperlink{ref5}{[5]} and Springer \hyperlink{ref9}{[9]}.}
\entry{1.5}{3.}{\textbf{Warning's second theorem.} Let $F_1, \dots, F_r \in \mathbb{F}_q[x_1, \dots, x_m]$ be polynomials of degrees $d_1, \dots, d_r \ge 1$, respectively. If $m > \sum_{i=1}^r d_i$ and the common zero set is nonempty, then the number of solutions of $F_1 = \dots = F_r = 0$ in $\mathbb{F}_q^m$ satisfies $N \ge q^{m - \sum_{i=1}^r d_i}$ (Warning \hyperlink{ref12}{[12]}, see also Schmidt \hyperlink{ref7}{[7, Theorem 1E, p.~137]} and the quotation of this bound in Zahid \hyperlink{ref15}{[15]}, preprint arXiv:1001.1055v1, PDF p.~11, Lemma~5). A homogeneous system always has the origin as a common zero, so the nonemptiness condition is automatic. Omitting an identically zero polynomial only decreases the sum of the degrees and thus strengthens the bound. In Section~4 we compare the number of zeros with the size $5^a$ of a singular subspace. We need the counting bound itself, since divisibility by the characteristic alone does not suffice.}
\entry{1.5}{4.}{\textbf{Genus formula for smooth plane curves.} If $C \subset \mathbb{P}^2$ is a smooth projective plane curve of degree $d$ over a field, its genus is $g = \frac{(d - 1)(d - 2)}{2}$ (The Stacks Project \hyperlink{ref10}{[10]}, \S53.9, tag 0BYA). In particular, a smooth plane cubic has genus $1$.}
\entry{1.5}{5.}{\textbf{Hasse--Weil bound for smooth projective curves.} No rational point need be given in advance. If $C$ is a smooth projective geometrically irreducible curve over $\mathbb{F}_q$ of genus $g$, then the number of its $\mathbb{F}_q$-rational points satisfies $|\#C(\mathbb{F}_q) - (q + 1)| \le 2 g \sqrt{q}$ (Weil \hyperlink{ref13}{[13]}, see also Schmidt \hyperlink{ref7}{[7]}).}
\entry{1.5}{6.}{\textbf{Sequential compactness of $\mathbb{Z}_5$.} The ring $\mathbb{Z}_5$ (and hence each of $\mathbb{Z}_5^m$, $5^{-E}\mathbb{Z}_5$ and $\mathbb{Z}_5^\times$) is sequentially compact in the $5$-adic topology.}

We give full proofs of all other lemmas, including the extraction of subsequences of integer sequences, Smith normal form for lattices over $\mathbb{Z}_5$ and the interlacing law for sections of codimension $1$, Hensel lifting in two variables and the entire finite field analysis.

\Needspace{6\baselineskip}
\Heading{2. Termination of minimization and height bounds for reduced mixed systems in fourteen variables}

Let $v_5(\cdot)$ denote the standard valuation on $\mathbb{Q}_5$ at the prime $5$, normalized by $v_5(5) = 1$, with $v_5(0) = +\infty$. Write $\mathbb{Z}_5 = \{a \in \mathbb{Q}_5 : v_5(a) \ge 0\}$ and $\mathbb{Z}_5^\times = \{a \in \mathbb{Z}_5 : v_5(a) = 0\}$.

In minimizing a mixed system consisting of a cubic form and a quadratic form, we encounter a difficulty with composition. For the underlying reduction method, see Schmidt \hyperlink{ref8}{[8]} and the definition in Zahid's preprint \hyperlink{ref15}{[15]}, arXiv:1001.1055v1 (p. 2 of the PDF). We do not invoke Zahid's minimization result for mixed systems. When we compose two steps of the form $F \mapsto 5^{-c_1}(F + LG)$, $G \mapsto 5^{-c_2}G$ with $c_1 < c_2$, the linear elimination term $L$ in the composite may have coefficients of negative $5$-adic valuation, and denominators may also occur upon reverting to the original variables. To ensure that the one-step relation is closed under composition, we allow $L \in \mathbb{Q}_5[x_1, \dots, x_{14}]$ from the outset in the definition of reduction and prove termination of minimization directly for this relation.

\Subheading{2.1 Extracting subsequences of integer sequences and interlacing for lattices}

\Needspace{4\baselineskip}\textbf{Lemma 2.1 (Subsequence extraction for integral linear forms).}\quad{}Let $A_1, \dots, A_l$ and $B_1, \dots, B_m$ be linear forms in $N$ variables with integer coefficients, and let $\{\mathbf{x}_k\}_{k=1}^\infty \subset \mathbb{Z}^N$ be a sequence of integer vectors such that for all $1 \le i \le l$ and $k \ge 1$ we have $A_i(\mathbf{x}_k) \ge 0$. Then there exist an infinite subsequence $\{\mathbf{y}_k\}_{k=1}^\infty$, an integer constant $M$, and an integer vector $\mathbf{a} \in \mathbb{Z}^N$ with the following properties.
\entry{1.5}{1.}{For all $1 \le i \le l$ we have $A_i(\mathbf{a}) \ge 0$.}
\entry{1.5}{2.}{For each $1 \le j \le m$, if $B_j(\mathbf{a}) > 0$, then $\lim_{k \to \infty} B_j(\mathbf{y}_k) = +\infty$. If $B_j(\mathbf{a}) \le 0$, then for all $k \ge 1$ we have $B_j(\mathbf{y}_k) \le M$.}

\textbf{Proof.}\quad{}We first establish an elementary fact about a single sequence of integers. \emph{Every sequence of integers $\{s_k\}_{k=1}^\infty \subset \mathbb{Z}$ has an infinite subsequence that is constant, strictly increasing (and hence tends to $+\infty$), or strictly decreasing (and hence tends to $-\infty$)}. Indeed, if some integer $c$ occurs infinitely often, taking all indices for which $s_k = c$ gives an infinite constant subsequence. Otherwise each integer occurs only finitely often, so for any positive integer $R$ the set $\{k : |s_k| \le R\}$ is finite. The sequence is therefore unbounded above or below and remains unbounded in that direction after the removal of any finite initial segment. If it is unbounded above, choose $k_1 < k_2 < \dots$ inductively so that $s_{k_{r+1}} > s_{k_r}$. By integrality, $s_{k_{r+1}} \ge s_{k_r} + 1 \to +\infty$. If it is unbounded below, the same argument gives an infinite strictly decreasing subsequence tending to $-\infty$.

Fix an ordering of the forms in the finite list $A_1, \dots, A_l, B_1, \dots, B_m$. Apply the preceding fact to the sequences of values of these $l + m$ linear forms in turn, passing each time to an infinite subsequence. Each such passage preserves any constancy or strict monotonicity already established. We thus obtain an infinite subsequence $\{\mathbf{y}_k\}_{k=1}^\infty$ along which each of the sequences $\{A_i(\mathbf{y}_k)\}_{k=1}^\infty$ and $\{B_j(\mathbf{y}_k)\}_{k=1}^\infty$ is constant, strictly increasing, or strictly decreasing. For each $1 \le i \le l$, the lower bound $A_i(\mathbf{y}_k) \ge 0$ rules out strict decrease, leaving only constancy or strict increase.

Set $\mathbf{a} := \mathbf{y}_2 - \mathbf{y}_1 \in \mathbb{Z}^N$. By linearity, for all $1 \le i \le l$ we have $A_i(\mathbf{a}) = A_i(\mathbf{y}_2) - A_i(\mathbf{y}_1) \ge 0$. For each $1 \le j \le m$, the three mutually exclusive possibilities show that $B_j(\mathbf{a}) = B_j(\mathbf{y}_2) - B_j(\mathbf{y}_1) > 0$ if and only if $\{B_j(\mathbf{y}_k)\}$ is strictly increasing, in which case integrality gives $\lim_{k \to \infty} B_j(\mathbf{y}_k) = +\infty$. Likewise, $B_j(\mathbf{a}) \le 0$ if and only if $\{B_j(\mathbf{y}_k)\}$ is constant or strictly decreasing, in which case for all $k \ge 1$ we have $B_j(\mathbf{y}_k) \le B_j(\mathbf{y}_1)$. This proves the lemma on taking $M := \max_{1 \le j \le m} B_j(\mathbf{y}_1)$ (if the list of $B$ forms is allowed to be empty, i.e., $m = 0$, we may take $M := 0$). $\square$

\Needspace{4\baselineskip}\textbf{Lemma 2.2 (Smith normal form for lattices over $\mathbb{Z}_5$ and interlacing for intersections in codimension $1$).}\quad{}Let $d \ge 2$, and let $\Lambda \subset \mathbb{Z}_5^d$ be a full-rank sublattice (so there exists $\tau \in M_d(\mathbb{Z}_5)$ with $\det \tau \ne 0$ such that $\Lambda = \tau \mathbb{Z}_5^d$).
\entry{1.5}{1.}{The module $\mathbb{Z}_5^d$ has a basis $\mathbf{w}_1, \dots, \mathbf{w}_d$ for which there exist nonnegative integers $0 \le u_1 \le u_2 \le \dots \le u_d$ such that}
\[
\Lambda = \bigoplus_{j=1}^d \mathbb{Z}_5 \big(5^{u_j} \mathbf{w}_j\big),\qquad \sum_{j=1}^d u_j = v_5(\det \tau).
\]
\entry{1.5}{2.}{Let $H \subset \mathbb{Z}_5^d$ be a direct summand of rank $d - 1$ (so there exists a primitive integral linear form $M \in \mathbb{Z}_5[y_1, \dots, y_d]$ such that $H = \ker M \cap \mathbb{Z}_5^d$), and set $\Lambda' := \Lambda \cap H$. Then $H$ has a $\mathbb{Z}_5$-basis $\mathbf{v}_1, \dots, \mathbf{v}_{d-1}$ with nonnegative integers $0 \le u'_1 \le \dots \le u'_{d-1}$ such that $\Lambda' = \bigoplus_{j=1}^{d-1} \mathbb{Z}_5(5^{u'_j} \mathbf{v}_j)$ and, for all $1 \le j \le d - 1$, we have the interlacing inequalities}
\[
u_j \le u'_j \le u_{j+1}.
\]

\textbf{Proof.}\quad{}1. We prove the Smith basis decomposition by induction on $d$ for any full-rank sublattice $\Lambda \subset \mathbb{Z}_5^d$. For $d = 1$, we clearly have $\Lambda = 5^{u_1}\mathbb{Z}_5$. Suppose that $d \ge 2$. Since $\Lambda$ is nonzero and of full rank, the minimum valuation of the pairings of linear functionals with lattice vectors, $u_1 := \min\{v_5(\ell(\mathbf{v})) : \mathbf{v} \in \Lambda,\ \ell \in (\mathbb{Z}_5^d)^*\} \in \mathbb{Z}_{\ge 0}$, is attained at some pair $(\mathbf{v}_1, \ell_1)$. By minimality, every coordinate of $\mathbf{v}_1$ has valuation $\ge u_1$, so $\mathbf{w}_1 := 5^{-u_1}\mathbf{v}_1 \in \mathbb{Z}_5^d$ and $\ell_1(\mathbf{w}_1) \in \mathbb{Z}_5^\times$. Multiplying $\ell_1$ by the inverse of this value, we may assume that $\ell_1(\mathbf{w}_1) = 1$. Thus $\mathbb{Z}_5^d = \mathbb{Z}_5 \mathbf{w}_1 \oplus \ker \ell_1$ and $\ker \ell_1 \cong \mathbb{Z}_5^{d-1}$. For any $\mathbf{v} \in \Lambda$, the minimality of $u_1$ gives $c := 5^{-u_1}\ell_1(\mathbf{v}) \in \mathbb{Z}_5$, whence $\mathbf{v} - c \mathbf{v}_1 \in \Lambda \cap \ker \ell_1$. It follows that $\Lambda = \mathbb{Z}_5(5^{u_1}\mathbf{w}_1) \oplus (\Lambda \cap \ker \ell_1)$. Moreover, $\Lambda \cap \ker \ell_1$ is a full-rank sublattice of $\ker \ell_1$, and the value of any linear functional on any vector in this sublattice has valuation $\ge u_1$. Applying the induction hypothesis to $\Lambda \cap \ker \ell_1 \subset \ker \ell_1$ gives the basis $\mathbf{w}_1, \dots, \mathbf{w}_d$ with exponents $0 \le u_1 \le \dots \le u_d$. Since $5^{u_1}\mathbf{w}_1, \dots, 5^{u_d}\mathbf{w}_d$ and $\tau e_1, \dots, \tau e_d$ both form bases of $\Lambda$ over $\mathbb{Z}_5$, both change-of-basis matrices belong to $\mathrm{GL}_d(\mathbb{Z}_5)$, so $\sum_{j=1}^d u_j = v_5(\det \tau)$.

\entry{1.5}{2.}{Since $M$ is primitive, there exists $\mathbf{z} \in \mathbb{Z}_5^d$ such that $M(\mathbf{z}) = 1$, whence $\mathbb{Z}_5^d = H \oplus \mathbb{Z}_5 \mathbf{z}$ and $H \cong \mathbb{Z}_5^{d-1}$. Also, there exists an integer $N \ge 0$ such that $5^N \mathbb{Z}_5^d \subset \Lambda$, so $5^N H \subset \Lambda'$ and $\Lambda'$ has full rank in $H$. By part 1, $H$ has a basis $\mathbf{v}_1, \dots, \mathbf{v}_{d-1}$ with exponents $0 \le u'_1 \le \dots \le u'_{d-1}$ such that $\Lambda' = \bigoplus_{j=1}^{d-1} \mathbb{Z}_5(5^{u'_j} \mathbf{v}_j)$. Fix $1 \le j \le d - 1$. We prove both interlacing inequalities by considering dimensions and projections modulo $5$.}
\entry{1.5}{\textbullet}{\textbf{Lower bound $u_j \le u'_j$}. Suppose to the contrary that $t := u'_j < u_j$. Set $U := \bigoplus_{i=1}^j \mathbb{Z}_5 \mathbf{v}_i \subset H$. Then $5^t U \subset \Lambda' \subset \Lambda$. Since $\mathbf{v}_1, \dots, \mathbf{v}_{d-1}$ extend to a basis of $\mathbb{Z}_5^d$, the reductions modulo $5$ given by $\overline{\mathbf{v}}_1, \dots, \overline{\mathbf{v}}_j$ are linearly independent in $\mathbb{F}_5^d$. Thus $\overline{U} := U / 5U \subset \mathbb{F}_5^d$ has $\mathbb{F}_5$-dimension $j$. Project $\overline{U}$ along the $(j - 1)$-dimensional subspace $\bigoplus_{i=1}^{j-1} \mathbb{F}_5 \overline{\mathbf{w}}_i$ onto $\bigoplus_{i=j}^d \mathbb{F}_5 \overline{\mathbf{w}}_i$. By dimension, the kernel of this projection cannot contain all of $\overline{U}$. Hence there is a primitive vector $\mathbf{v} \in U \setminus 5U$ such that, in the basis $\mathbf{w}_1, \dots, \mathbf{w}_d$, its $i$th coordinate belongs, for some $i \ge j$, to $\mathbb{Z}_5^\times$. On the other hand, $5^t \mathbf{v} \in \Lambda = \bigoplus_{l=1}^d \mathbb{Z}_5(5^{u_l}\mathbf{w}_l)$ forces the valuation of the $i$th coordinate of the scaled vector to satisfy $t \ge u_i \ge u_j$, a contradiction.}
\entry{1.5}{\textbullet}{\textbf{Upper bound $u'_j \le u_{j+1}$}. Suppose to the contrary that $t := u_{j+1} < u'_j$. Set $U := \bigoplus_{i=1}^{j+1} \mathbb{Z}_5 \mathbf{w}_i \subset \mathbb{Z}_5^d$ and write $U' := U \cap H$. Consider the restriction of the primitive linear form $M$ to $U$. If $M|_U \equiv 0$, then $U' = U$ has rank $j + 1$. Otherwise divide $M|_U$ by the power of five whose exponent is the minimum $5$-adic valuation of its coefficients. This gives a primitive linear form on $U$ whose kernel $U'$ is a direct summand of $U$ (and also of $H$) of rank $j$. In either case, $U'$ is a direct summand of $H$ of rank $\ge j$. Thus $\overline{U'} := U' / 5U' \subset H / 5H$ has $\mathbb{F}_5$-dimension $\ge j$, and $5^t U' \subset \Lambda \cap H = \Lambda'$. Projecting $\overline{U'}$ along the $(j - 1)$-dimensional subspace $\bigoplus_{i=1}^{j-1} \mathbb{F}_5 \overline{\mathbf{v}}_i$ onto $\bigoplus_{i=j}^{d-1} \mathbb{F}_5 \overline{\mathbf{v}}_i$, we find a vector $\mathbf{v} \in U' \setminus 5U'$ whose coordinate along some $\mathbf{v}_i$ ($i \ge j$) is a unit. But $5^t \mathbf{v} \in \Lambda'$ forces $t \ge u'_i \ge u'_j$, a contradiction. $\square$}

\Subheading{2.2 Termination of minimization on the weight polyhedron $P_{14}$ for fourteen variables}

Define the rational weight polyhedron
\[
P_{14} := \left\{(\alpha, \beta) \in \mathbb{Q}_{>0}^2 : \alpha \le \frac{10}{3},\quad \beta \le \frac{5}{2},\quad 3\alpha + 2\beta \le 14\right\}.
\]
Fix $(\alpha, \beta) \in P_{14}$. Consider an integral system $(F, G) \in \mathbb{Z}_5[y_1, \dots, y_{14}]^2$ in fourteen variables, where $F$ is a homogeneous cubic form and $G$ a homogeneous quadratic form, with the zero polynomial allowed in either case. Suppose there exist an integral system $(F', G') \in \mathbb{Z}_5[x_1, \dots, x_{14}]^2$, nonnegative integers $c_1, c_2 \in \mathbb{Z}_{\ge 0}$, a nonsingular integral matrix $\tau \in M_{14}(\mathbb{Z}_5)$ (i.e., $\det \tau \ne 0$), and a linear form over $\mathbb{Q}_5$, say $L \in \mathbb{Q}_5[x_1, \dots, x_{14}]$, such that
\[
F'(x) = 5^{-c_1}\big(F(\tau x) + L(x)G(\tau x)\big),\qquad G'(x) = 5^{-c_2}G(\tau x),
\]
and the gain is strictly positive, i.e.,
\[
\alpha c_1 + \beta c_2 - v_5(\det \tau) > 0,
\]
We then write $(F, G) \succ_{(\alpha, \beta)} (F', G')$. It is easy to verify that if $(F, G) \succ_{(\alpha, \beta)} (F', G')$, then for any nonzero vector $x^* \in \mathbb{Q}_5^{14}$ satisfying $F'(x^*) = G'(x^*) = 0$, the fact that $\tau \in \mathrm{GL}_{14}(\mathbb{Q}_5)$ implies that $y^* := \tau x^* \ne 0$ satisfies $G(y^*) = 5^{c_2}G'(x^*) = 0$ and $F(y^*) = 5^{c_1}F'(x^*) - L(x^*)G(y^*) = 0$. Thus one system has a nontrivial solution in $\mathbb{Q}_5^{14}$ if and only if the other does.

If there is an infinite descending chain $(F, G) = (F^{(0)}, G^{(0)}) \succ_{(\alpha, \beta)} (F^{(1)}, G^{(1)}) \succ_{(\alpha, \beta)} \cdots$, we say that $(F, G)$ is $(\alpha, \beta)$-bottomless. If there is no $(F', G')$ such that $(F, G) \succ_{(\alpha, \beta)} (F', G')$, we say that $(F, G)$ is $(\alpha, \beta)$-reduced.

\Needspace{4\baselineskip}\textbf{Theorem 2.3 (Termination of minimization for mixed systems in fourteen variables).}\quad{}Fix $(\alpha, \beta) \in P_{14}$. If an integral system $(F, G) \in \mathbb{Z}_5[y_1, \dots, y_{14}]^2$ in fourteen variables (with $F$ cubic and $G$ quadratic) is $(\alpha, \beta)$-bottomless, then $(F, G)$ has a nontrivial common zero in $\mathbb{Q}_5^{14}$. Equivalently, if the only common zero in $\mathbb{Q}_5^{14}$ of an integral system $(F, G)$ is the trivial one, then no infinite $(\alpha, \beta)$-descending chain starts at this system. Consequently, under this last hypothesis, every $(\alpha, \beta)$-reduction process continued until no further descent is possible terminates after finitely many steps at an $(\alpha, \beta)$-reduced integral representative $(F^*, G^*)$.

\textbf{Proof.}\quad{}Suppose to the contrary that $(F, G)$ has only the trivial common zero in $\mathbb{Q}_5^{14}$ and is $(\alpha, \beta)$-bottomless. Since $14 \ge 10 > 5$, the theorems on quadratic forms in five variables and cubic forms in ten variables imply that $F \not\equiv 0$ and $G \not\equiv 0$. Choose a positive integer $Q$ such that $Q\alpha, Q\beta \in \mathbb{Z}_{>0}$. At each step of the descending chain, integrality gives $Q\alpha c_{1,m} + Q\beta c_{2,m} - Q v_5(\det \tau_m) \ge 1$.

We first verify the composition formula by induction on the number of steps. If after $m$ steps we have $F^{(m)}(x) = 5^{-C_1}(F(\tau x) + L(x)G(\tau x))$ and $G^{(m)}(x) = 5^{-C_2}G(\tau x)$, then composing with one more step $(c'_1, c'_2, \tau', L')$ gives
\[
G^{(m+1)}(x) = 5^{-(C_2 + c'_2)}G(\tau\tau' x),
\]
\[
F^{(m+1)}(x) = 5^{-(C_1 + c'_1)}\Big(F(\tau\tau' x) + \big(L(\tau' x) + 5^{C_1 - C_2}L'(x)\big)G(\tau\tau' x)\Big),
\]
where $\tau\tau' \in M_{14}(\mathbb{Z}_5)$ satisfies $v_5(\det(\tau\tau')) = v_5(\det \tau) + v_5(\det \tau')$ and $L(\tau' x) + 5^{C_1 - C_2}L'(x) \in \mathbb{Q}_5[x]$ is again a linear form. Thus, for each positive integer $k \ge 1$, composing the first $kQ$ steps of the descending chain yields a nonsingular matrix $\tau_k \in M_{14}(\mathbb{Z}_5)$ (write $s_k := v_5(\det \tau_k) \ge 0$), nonnegative integers $C_{1,k}, C_{2,k} \in \mathbb{Z}_{\ge 0}$, and a linear form $L_k \in \mathbb{Q}_5[x]$. Setting $\hat{L}_k(y) := L_k(\tau_k^{-1}y) \in \mathbb{Q}_5[y]$ and writing $\Lambda_k := \tau_k \mathbb{Z}_5^{14} \subset \mathbb{Z}_5^{14}$ for the corresponding lattice, we obtain
\[
Q\alpha C_{1,k} + Q\beta C_{2,k} - Q s_k \ge Qk, \tag{2.1}
\]
\[
\forall y \in \Lambda_k:\quad v_5\big(G(y)\big) \ge C_{2,k},\qquad v_5\big(F(y) + \hat{L}_k(y)G(y)\big) \ge C_{1,k}. \tag{2.2}
\]

Let $M_F, M_G$ be the unique symmetric multilinear forms associated with $F, G$, respectively, and for any linear form $\hat{L}$ write $M_{F + \hat{L}G}(z_1, z_2, z_3) = M_F(z_1, z_2, z_3) + \frac{1}{3}\sum_{\mathrm{cyc}} \hat{L}(z_1)M_G(z_2, z_3)$. The characteristic-$0$ polarization identities
\[
6 M_R(z_1, z_2, z_3) = R(z_1 + z_2 + z_3) - R(z_1 + z_2) - R(z_1 + z_3) - R(z_2 + z_3) + R(z_1) + R(z_2) + R(z_3),
\]
\[
2 M_G(z_1, z_2) = G(z_1 + z_2) - G(z_1) - G(z_2)
\]
together with $v_5(6) = v_5(2) = 0$ and (2.2) immediately give, for all $z_1, z_2, z_3 \in \Lambda_k$,
\[
v_5\big(6 M_{F + \hat{L}_k G}(z_1, z_2, z_3)\big) \ge C_{1,k},\qquad v_5\big(2 M_G(z_1, z_2)\big) \ge C_{2,k}. \tag{2.3}
\]

By Lemma 2.2(1), for each $k \ge 1$ the module $\mathbb{Z}_5^{14}$ has a basis $\mathbf{w}_{1,k}, \dots, \mathbf{w}_{14,k}$ with integer exponents $0 \le u_{1,k} \le u_{2,k} \le \dots \le u_{14,k}$ (satisfying $\sum_{j=1}^{14} u_{j,k} = s_k$) such that $\Lambda_k = \bigoplus_{j=1}^{14} \mathbb{Z}_5(5^{u_{j,k}}\mathbf{w}_{j,k})$.

\textbf{Case A (There is an infinite subsequence along which $\hat{L}_k \equiv 0$)}. By sequential compactness of $\mathbb{Z}_5^{14}$, we may pass to a further subsequence along which, for every $1 \le j \le 14$, we have $\mathbf{w}_{j,k} \to \mathbf{w}_j \in \mathbb{Z}_5^{14}$. Since for every $k$ we have $\det(\mathbf{w}_{1,k}, \dots, \mathbf{w}_{14,k}) \in \mathbb{Z}_5^\times$, passing to the limit gives $\det(\mathbf{w}_1, \dots, \mathbf{w}_{14}) \in \mathbb{Z}_5^\times$. Thus $\mathbf{w}_1, \dots, \mathbf{w}_{14}$ form a basis of $\mathbb{Z}_5^{14}$ (and also of $\mathbb{Q}_5^{14}$). Relabel the subsequence by $k = 1, 2, \dots$ (the original index is $\ge k$, so the right-hand side of (2.1) is still $\ge Qk$). For the integer vectors $\mathbf{x}_k = (u_{1,k}, \dots, u_{14,k}, C_{1,k}, C_{2,k}) \in \mathbb{Z}_{\ge 0}^{16}$, we apply Lemma 2.1 with the following finite lists of forms.
\entry{1.5}{\textbullet}{The nonnegative linear forms $A$ are $u_1,\ u_{j+1} - u_j\ (1 \le j \le 13),\ C_1,\ C_2$.}
\entry{1.5}{\textbullet}{The target linear forms $B$ are $B_0 := Q\alpha C_1 + Q\beta C_2 - Q\sum_{j=1}^{14} u_j$, $B^{(F)}_{i,j,l} := C_1 - u_i - u_j - u_l$ ($1 \le i, j, l \le 14$), and $B^{(G)}_{i,j} := C_2 - u_i - u_j$ ($1 \le i, j \le 14$).}

Applying Lemma 2.1, we obtain an infinite subsequence $\{\mathbf{y}_k\}$, a constant $M$, and an integer vector $\mathbf{a} = (a_1, \dots, a_{14}, b_1, b_2)$ satisfying $0 \le a_1 \le \dots \le a_{14}$ and $b_1, b_2 \ge 0$. Since $B_0(\mathbf{y}_k) \ge Qk \to +\infty$, the sequence is unbounded above, and we must have $B_0(\mathbf{a}) > 0$, i.e.,
\[
S := \sum_{j=1}^{14} a_j < \alpha b_1 + \beta b_2.
\]
If $a_i + a_j + a_l < b_1$, then $B^{(F)}_{i,j,l}(\mathbf{a}) > 0$, so $B^{(F)}_{i,j,l}(\mathbf{y}_k) \to +\infty$. Substitution of the triple $(5^{u_{i,k}}\mathbf{w}_{i,k}, 5^{u_{j,k}}\mathbf{w}_{j,k}, 5^{u_{l,k}}\mathbf{w}_{l,k}) \in \Lambda_k^3$ into (2.3) gives $v_5(6 M_F(\mathbf{w}_{i,k}, \mathbf{w}_{j,k}, \mathbf{w}_{l,k})) \ge B^{(F)}_{i,j,l}(\mathbf{y}_k) \to +\infty$. Passing to the limit yields $M_F(\mathbf{w}_i, \mathbf{w}_j, \mathbf{w}_l) = 0$. Similarly, $a_i + a_j < b_2 \implies M_G(\mathbf{w}_i, \mathbf{w}_j) = 0$.

Using the fact that $(F, G)$ has no nontrivial common zero together with the theorems on quadratic forms in five variables and cubic forms in ten variables, we obtain the following bounds.
\entry{1.5}{\textbullet}{If $2 a_{10} < b_2$, then $G$ vanishes identically on the $10$-dimensional subspace $\operatorname{span}_{\mathbb{Q}_5}(\mathbf{w}_1, \dots, \mathbf{w}_{10})$, whereas the restriction of $F$ to this $10$-dimensional subspace has a nontrivial zero, a contradiction. Hence $2 a_{10} \ge b_2$.}
\entry{1.5}{\textbullet}{If $3 a_5 < b_1$, then $F$ vanishes identically on the $5$-dimensional subspace $\operatorname{span}_{\mathbb{Q}_5}(\mathbf{w}_1, \dots, \mathbf{w}_5)$, whereas the restriction of $G$ to this $5$-dimensional subspace has a nontrivial zero, a contradiction. Hence $3 a_5 \ge b_1$.}
\entry{1.5}{\textbullet}{If $3 a_1 < b_1$ and $2 a_1 < b_2$, then $F(\mathbf{w}_1) = G(\mathbf{w}_1) = 0$, a contradiction since $\mathbf{w}_1 \ne 0$. Hence $3 a_1 \ge b_1$ or $2 a_1 \ge b_2$.}

If $3 a_1 \ge b_1$, then $(\alpha, \beta) \in P_{14}$ gives
\[
\alpha b_1 + \beta b_2 \le 3\alpha a_1 + 2\beta a_{10} = (3\alpha + 2\beta)a_1 + 2\beta(a_{10} - a_1) \le 14 a_1 + 5(a_{10} - a_1) = 9 a_1 + 5 a_{10} \le S;
\]
if $2 a_1 \ge b_2$, we similarly obtain
\[
\alpha b_1 + \beta b_2 \le 3\alpha a_5 + 2\beta a_1 = (3\alpha + 2\beta)a_1 + 3\alpha(a_5 - a_1) \le 14 a_1 + 10(a_5 - a_1) = 4 a_1 + 10 a_5 \le S.
\]
Both cases contradict $S < \alpha b_1 + \beta b_2$.

\textbf{Case B (for all sufficiently large $k$ we have $\hat{L}_k \not\equiv 0$)}. After discarding finitely many terms, we may assume that for every $k \ge 1$ we have $\hat{L}_k \not\equiv 0$. For each $k$, multiply $\hat{L}_k$ by a suitable integral power of $5$ to obtain a primitive integral linear form $M_k \in \mathbb{Z}_5[y_1, \dots, y_{14}]$, and put $H_k := \ker M_k \cap \mathbb{Z}_5^{14} = \ker \hat{L}_k \cap \mathbb{Z}_5^{14}$ and $\Lambda'_k := \Lambda_k \cap H_k$. By Lemma 2.2(2), the module $H_k$ has a $\mathbb{Z}_5$-basis $\mathbf{v}_{1,k}, \dots, \mathbf{v}_{13,k}$ with integer exponents $0 \le u'_{1,k} \le \dots \le u'_{13,k}$ such that $\Lambda'_k = \bigoplus_{j=1}^{13} \mathbb{Z}_5(5^{u'_{j,k}}\mathbf{v}_{j,k})$ and such that for every $1 \le j \le 13$ we have the interlacing inequalities
\[
u_{j,k} \le u'_{j,k} \le u_{j+1,k}. \tag{2.4}
\]

Denote the scalar values on the moving basis by $\ell_{j,k} := \hat{L}_k(\mathbf{w}_{j,k}) \in \mathbb{Q}_5$ ($1 \le j \le 14$). For $j = 1, \dots, 14$ in turn, consider the sequence $\{v_5(\ell_{j,k})\}$.
\entry{1.5}{\textbullet}{If there is an integer $E_j \ge 0$ such that $v_5(\ell_{j,k}) \ge -E_j$ for infinitely many $k$, put $j$ in $I_{\mathrm{bdd}}$ and use the sequential compactness of $5^{-E_j}\mathbb{Z}_5$ to pass to a subsequence along which $\ell_{j,k} \to \ell_j \in 5^{-E_j}\mathbb{Z}_5$.}
\entry{1.5}{\textbullet}{Otherwise $v_5(\ell_{j,k}) \to -\infty$. Put $j$ in $I_{-\infty}$, discard finitely many terms so that $e_{j,k} := -v_5(\ell_{j,k}) \in \mathbb{Z}_{>0}$, and use the sequential compactness of $\mathbb{Z}_5^\times$ to pass to a subsequence along which $\theta_{j,k} := 5^{e_{j,k}}\ell_{j,k} \to \theta_j \in \mathbb{Z}_5^\times$.}

For $j \in I_{\mathrm{bdd}}$, set $e_{j,k} := 0$. By the sequential compactness of $\mathbb{Z}_5^{14}$, pass to a further subsequence along which $\mathbf{w}_{j,k} \to \mathbf{w}_j$ ($1 \le j \le 14$) and $\mathbf{v}_{j,k} \to \mathbf{v}_j$ ($1 \le j \le 13$). As in Case A, the limit vectors $\mathbf{w}_1, \dots, \mathbf{w}_{14}$ form a basis of $\mathbb{Z}_5^{14}$. For each $k$, the basis $\mathbf{v}_{1,k}, \dots, \mathbf{v}_{13,k}$ extends to a basis of $\mathbb{Z}_5^{14}$, so its reductions modulo $5$ are linearly independent in $\mathbb{F}_5^{14}$. Thus the limits $\overline{\mathbf{v}}_1, \dots, \overline{\mathbf{v}}_{13}$ are linearly independent modulo $5$, and hence $\mathbf{v}_1, \dots, \mathbf{v}_{13}$ are linearly independent in $\mathbb{Q}_5^{14}$.

Reindex the resulting subsequence by $k = 1, 2, \dots$ (so that (2.1) still holds). To the $43$-dimensional integer vectors $\mathbf{x}_k = (u_{1,k}, \dots, u_{14,k},\allowbreak\ u'_{1,k}, \dots, u'_{13,k},\allowbreak\ C_{1,k},\allowbreak\ C_{2,k},\allowbreak\ e_{1,k}, \dots, e_{14,k}) \in \mathbb{Z}_{\ge 0}^{43}$ we apply Lemma 2.1 with the following finite lists.
\entry{1.5}{\textbullet}{The nonnegative linear forms $A$ are $u_1,\ C_1,\ C_2,\ e_j\ (1 \le j \le 14),\ -e_j\ (j \in I_{\mathrm{bdd}})$ and all $26$ interlacing forms $u'_j - u_j,\ u_{j+1} - u'_j\ (1 \le j \le 13)$.}
\entry{1.5}{\textbullet}{We take the following target linear forms $B$.}
\entry{2.6}{1.}{$B_0 := Q\alpha C_1 + Q\beta C_2 - Q\sum_{j=1}^{14} u_j$.}
\entry{2.6}{2.}{$B^{(G)}_{i,j} := C_2 - u_i - u_j$ ($1 \le i, j \le 14$).}
\entry{2.6}{3.}{$B^{(F')}_{i,j,l} := C_1 - u'_i - u'_j - u'_l$ and $B^{(G')}_{i,j} := C_2 - u'_i - u'_j$ ($1 \le i, j, l \le 13$).}
\entry{2.6}{4.}{$B^{(\mathrm{bdd})}_{i,j,l} := C_1 - u_i - u_j - u_l$ ($i, j, l \in I_{\mathrm{bdd}}$).}
\entry{2.6}{5.}{$B^{(\bigstar)}_{r;i,j} := C_1 + e_r - u_r - u'_i - u'_j$ ($r \in I_{-\infty},\ 1 \le i, j \le 13$).}
\entry{2.6}{6.}{If $1 \in I_{-\infty}$, also include $B^{(1,F)} := C_1 - 3 u_1$ and $B^{(1,LG)} := C_2 - 2 u_1 - e_1$.}

By applying Lemma 2.1 to this sequence, we obtain a subsequence $\{\mathbf{y}_k\}$ and an integer vector $\mathbf{a} = (a_1, \dots, a_{14},\ a'_1, \dots, a'_{13},\ b_1, b_2,\ \varepsilon_1, \dots, \varepsilon_{14})$ satisfying the interlacing inequalities
\[
0 \le a_1 \le a'_1 \le a_2 \le a'_2 \le \dots \le a'_{13} \le a_{14},
\]
the nonnegativity conditions $b_1, b_2, \varepsilon_j \ge 0$ (and for $j \in I_{\mathrm{bdd}}$ we have $\varepsilon_j = 0$), and, since $B_0(\mathbf{y}_k) \ge Qk \to +\infty$, the strict inequality
\[
S := \sum_{j=1}^{14} a_j < \alpha b_1 + \beta b_2. \tag{2.5}
\]

Throughout the rest of the argument we work along the subsequence $\{\mathbf{y}_k\}$. Using $B^{(G)}_{i,j}$, $B^{(F')}_{i,j,l}$, $B^{(G')}_{i,j}$ and $\hat{L}_k|_{H_k} \equiv 0$ together with (2.3) and the theorems on quadratic forms in five variables and cubic forms in ten variables, we obtain, exactly as in Case A, the three basic constraints
\[
2 a_{10} \ge b_2,\qquad 3 a'_5 \ge b_1,\qquad \max(3 a'_1 - b_1,\ 2 a'_1 - b_2) \ge 0. \tag{2.6}
\]

We distinguish two subcases.

\entry{1.5}{\textbullet}{\textbf{Subcase B.1 ($\{1, \dots, 5\} \subset I_{\mathrm{bdd}}$)}. On the $5$-dimensional subspace $V_5 := \operatorname{span}_{\mathbb{Q}_5}(\mathbf{w}_1, \dots, \mathbf{w}_5)$, define a fixed linear form by $\hat{L}(\mathbf{w}_j) := \ell_j$ ($1 \le j \le 5$), and set $F^* := F + \hat{L}G$. For any $i, j, l \in \{1, \dots, 5\}$, the convergence $\mathbf{w}_{i,k} \to \mathbf{w}_i$ and the scalar limit $\ell_{i,k} = \hat{L}_k(\mathbf{w}_{i,k}) \to \ell_i = \hat{L}(\mathbf{w}_i)$ on the moving basis give}
\[
\begin{aligned}6 M_{F + \hat{L}_k G}(\mathbf{w}_{i,k}, \mathbf{w}_{j,k}, \mathbf{w}_{l,k})&={}\\[-1pt]&\quad 6 M_F(\mathbf{w}_{i,k}, \mathbf{w}_{j,k}, \mathbf{w}_{l,k}) + 2\sum_{\mathrm{cyc}} \ell_{i,k} M_G(\mathbf{w}_{j,k}, \mathbf{w}_{l,k})\\&\quad\longrightarrow 6 M_{F^*}(\mathbf{w}_i, \mathbf{w}_j, \mathbf{w}_l).\end{aligned}
\]
\follow{1.1}{Whenever $a_i + a_j + a_l < b_1$, we have $B^{(\mathrm{bdd})}_{i,j,l}(\mathbf{y}_k) \to +\infty$, so (2.3) gives $M_{F^*}(\mathbf{w}_i, \mathbf{w}_j, \mathbf{w}_l) = 0$. Since $(F^*, G)$ has exactly the same zero set on $V_5$ as $(F, G)$, we have $3 a_5 \ge b_1$ and $\max(3a_1 - b_1, 2a_1 - b_2) \ge 0$. Combining these inequalities with $2 a_{10} \ge b_2$ as at the end of Case A gives $S \ge \alpha b_1 + \beta b_2$, contradicting (2.5).}

\entry{1.5}{\textbullet}{\textbf{Subcase B.2 (there exists $r \in \{1, \dots, 5\} \cap I_{-\infty}$)}. For any $1 \le i, j \le 13$, substitute the triple
\[
(5^{u_{r,k}}\mathbf{w}_{r,k},\ 5^{u'_{i,k}}\mathbf{v}_{i,k},\ 5^{u'_{j,k}}\mathbf{v}_{j,k}) \in \Lambda_k^3
\]
into (2.3). Since $\hat{L}_k(\mathbf{v}_{i,k}) = \hat{L}_k(\mathbf{v}_{j,k}) = 0$, both cross terms vanish identically. Using $\ell_{r,k} = 5^{-e_{r,k}}\theta_{r,k}$ and multiplying both sides by $5^{e_{r,k} - u_{r,k} - u'_{i,k} - u'_{j,k}}$, we obtain}
\[
v_5\Big(6 \cdot 5^{e_{r,k}} M_F(\mathbf{w}_{r,k}, \mathbf{v}_{i,k}, \mathbf{v}_{j,k}) + 2\theta_{r,k} M_G(\mathbf{v}_{i,k}, \mathbf{v}_{j,k})\Big) \ge B^{(\bigstar)}_{r;i,j}(\mathbf{y}_k).
\]
\follow{1.1}{If $a'_i + a'_j < b_1 + \varepsilon_r - a_r$, then $B^{(\bigstar)}_{r;i,j}(\mathbf{y}_k) \to +\infty$. We also have $e_{r,k} \to +\infty$ (so $5^{e_{r,k}} \to 0$, while $M_F(\mathbf{w}_{r,k}, \mathbf{v}_{i,k}, \mathbf{v}_{j,k})$ remains bounded) and $\theta_{r,k} \to \theta_r \in \mathbb{Z}_5^\times$. Passing to the limit gives $2\theta_r M_G(\mathbf{v}_i, \mathbf{v}_j) = 0$, hence $M_G(\mathbf{v}_i, \mathbf{v}_j) = 0$. Since $G$ cannot vanish identically on the $10$-dimensional subspace $\operatorname{span}_{\mathbb{Q}_5}(\mathbf{v}_1, \dots, \mathbf{v}_{10})$ (otherwise the theorem on cubic forms in ten variables would give a common zero), we must have}
\[
2 a'_{10} \ge b_1 + \varepsilon_r - a_r \ge b_1 - a_5. \tag{2.7}
\]
\follow{1.1}{We next consider the index $1$.}
\entry{2.6}{\textbullet}{If $1 \in I_{\mathrm{bdd}}$, we work on the one-dimensional space $\mathbb{Q}_5 \mathbf{w}_1$ and pass to the limit $\ell_{1,k} \to \ell_1$ as in Subcase B.1, obtaining $\max(3a_1 - b_1, 2a_1 - b_2) \ge 0$.}
\entry{2.6}{\textbullet}{Suppose that $1 \in I_{-\infty}$, $3a_1 < b_1$ and $2a_1 + \varepsilon_1 < b_2$. Then $B^{(1,F)}(\mathbf{y}_k) \to +\infty$ and $B^{(1,LG)}(\mathbf{y}_k) \to +\infty$. Moreover, $\varepsilon_1 \ge 0$ implies $2a_1 < b_2$, so $B^{(G)}_{1,1}(\mathbf{y}_k) = C_{2,k} - 2u_{1,k} \to +\infty$. Substituting $5^{u_{1,k}}\mathbf{w}_{1,k} \in \Lambda_k$ into (2.2) gives $v_5(G(\mathbf{w}_{1,k})) \ge C_{2,k} - 2u_{1,k} \to +\infty$ (hence $G(\mathbf{w}_1) = 0$) and $v_5(F(\mathbf{w}_{1,k}) + \ell_{1,k}G(\mathbf{w}_{1,k})) \ge B^{(1,F)}(\mathbf{y}_k)$, while $v_5(\ell_{1,k}G(\mathbf{w}_{1,k})) \ge C_{2,k} - 2u_{1,k} - e_{1,k} = B^{(1,LG)}(\mathbf{y}_k)$. By the non-Archimedean triangle inequality,}
\[
v_5\big(F(\mathbf{w}_{1,k})\big) \ge \min\big(B^{(1,F)}(\mathbf{y}_k),\ B^{(1,LG)}(\mathbf{y}_k)\big) \longrightarrow +\infty,
\]
\follow{2.2}{so $F(\mathbf{w}_1) = 0$, contradicting the absence of a nontrivial common zero. Thus if $1 \in I_{-\infty}$ and $3a_1 < b_1$, we must have $\varepsilon_1 \ge b_2 - 2a_1$. Taking $r = 1$ in (2.7) immediately gives}
\[
2 a'_{10} \ge b_1 + \varepsilon_1 - a_1 \ge b_1 + b_2 - 3a_1 \implies 2 a'_{10} + 3 a_1 \ge b_1 + b_2. \tag{2.8}
\]

\follow{1.1}{We now derive a contradiction by a purely algebraic argument. Put $x := b_1/3 \ge 0$, $y := b_2/2 \ge 0$ and $(t, u, v, w, z, h) := (a_1, a'_1, a_5, a'_5, a_{10}, a'_{10})$. The interlacing inequalities $0 \le t \le u \le v \le w \le z \le h$ give the bounds $a_2, a_3, a_4 \ge u$, $a_6, \dots, a_9 \ge w$ and $a_{11}, \dots, a_{14} \ge h$ for the respective groups of terms, whence}
\[
S = \sum_{j=1}^{14} a_j \ge t + 3u + v + 4w + z + 4h.
\]
\follow{1.1}{By (2.6) and (2.7), we have $w \ge x$, $z \ge y$ (hence $h \ge z \ge \max(x, y)$), $v \ge u \ge \min(x, y)$ and $2h + v \ge 3x$, so $v + 4h = (v + 2h) + 2h \ge 3x + 2x = 5x$. We shall prove that if $x \ge y$ then $S \ge 10x + 4y$, and if $x \le y$ then $S \ge 9x + 5y$.}
\entry{2.6}{\textbullet}{\textbf{Branch 1 ($t \ge \min(x, y)$)}.}
\entry{3.7}{\textbullet}{If $x \ge y$, then $\min(x, y) = y$, and we have $t \ge y$, $3u \ge 3y$, $4w \ge 4x$, $z \ge w \ge x$ and $v + 4h \ge 5x$. Adding these inequalities gives $S \ge 10x + 4y$.}
\entry{3.7}{\textbullet}{If $x \le y$, then $\min(x, y) = x$, and we have $t + 3u + v + 4w \ge 9x$ and $z + 4h \ge 5y$. Adding these inequalities gives $S \ge 9x + 5y$.}
\entry{2.6}{\textbullet}{\textbf{Branch 2 ($t < \min(x, y)$)}. In this case $3a_1 < b_1$ and $2a_1 < b_2$, ruling out $1 \in I_{\mathrm{bdd}}$. Thus $1 \in I_{-\infty}$ and (2.8) holds, that is, $2h + 3t \ge 3x + 2y$. It follows that $4h \ge 4y + 6(x - t)$.}
\entry{3.7}{\textbullet}{If $x \ge y$, then $t < y \le x$, $3u + v \ge 4y$ and $4w + z \ge 5x$, so}
\[
S \ge t + 4y + 5x + 4y + 6(x - t) = (10x + 4y) + (x - t) + 4(y - t) > 10x + 4y.
\]
\entry{3.7}{\textbullet}{If $x \le y$, then $t < x \le y$, $3u + v \ge 4x$, $4w \ge 4x$ and $z \ge y$, so}
\[
S \ge t + 4x + 4x + y + 4y + 6(x - t) = (9x + 5y) + 5(x - t) > 9x + 5y.
\]

\follow{1.1}{Finally, take any $(\alpha, \beta) \in P_{14}$ (so $3\alpha \le 10,\ 2\beta \le 5,\ 3\alpha + 2\beta \le 14$).}
\entry{2.6}{\textbullet}{If $x \ge y$, then $\alpha b_1 + \beta b_2 = (3\alpha + 2\beta)y + 3\alpha(x - y) \le 14y + 10(x - y) = 10x + 4y \le S$.}
\entry{2.6}{\textbullet}{If $x \le y$, then $\alpha b_1 + \beta b_2 = (3\alpha + 2\beta)x + 2\beta(y - x) \le 14x + 5(y - x) = 9x + 5y \le S$.}
\follow{1.1}{Both cases contradict (2.5), completing the proof of Theorem 2.3. $\square$}

\Subheading{2.3 Invariants over finite fields and lower bounds for the heights of the reduced system modulo $5$}

Let $K$ be a field (we take $K = \mathbb{F}_5$ below), and let $n \ge 1$.
\entry{1.5}{\textbullet}{\textbf{Height $h$ and number of essential variables $o$ of a single form}. In $K[x_1, \dots, x_n]$, let $P$ be a homogeneous polynomial of positive degree or the zero polynomial. To define its \textbf{height} $h(P)$, consider the condition that the restriction $P|_W$ vanish identically as a polynomial. Among all linear subspaces $W \subset K^n$ satisfying this condition, the height is the minimum codimension $\operatorname{codim}_K(W) = n - \dim W$. Equivalently, we seek linearly independent linear forms $\ell_1, \dots, \ell_h$ such that $P = \sum_{i=1}^h \ell_i H_i$. The height is the least nonnegative integer $h$ for which such a representation exists. In particular, $h(0) = 0$. Define the \textbf{redundancy subspace} of $P$ by}
\[
R(P) := \big\{v \in K^n : P(x + tv) \equiv P(x) \text{ (as polynomials in } K[x_1, \dots, x_n, t] \text{)}\big\},
\]
\follow{1.1}{and define the \textbf{order (number of essential variables)} of $P$ by $o(P) := \operatorname{codim}_K R(P)$. Equivalently, we allow changes of variables $\tau \in \mathrm{GL}_n(K)$ so that $P(\tau x)$ involves only $m$ variables. The order is the least such nonnegative integer $m$. Since $P(0) = 0$, the definition of redundancy gives $P|_{R(P)} \equiv 0$ as a polynomial identity, so we always have $h(P) \le \operatorname{codim}_K R(P) = o(P)$.}
\entry{1.5}{\textbullet}{\textbf{Equivalence, height $h(f, g)$ and order $o(f, g)$ of a mixed system}. Over $K$, two mixed systems in $n$ variables, $(f, g)$ and $(f', g')$ (with $f, f'$ cubic and $g, g'$ quadratic), are \textbf{equivalent as systems} if there exist an invertible linear transformation $\tau \in \mathrm{GL}_n(K)$ and a linear form $l \in K[x_1, \dots, x_n]$ such that}
\[
f'(x) = (f - lg)(\tau x),\qquad g'(x) = g(\tau x).
\]
\follow{1.1}{To define the \textbf{height} $h(f, g)$ of a mixed system, require that the restrictions $f|_W$ and $g|_W$ both vanish identically as polynomials. The height is the minimum codimension of a linear subspace $W \subset K^n$ satisfying this condition. Clearly $g|_W \equiv 0$ and $f|_W \equiv 0$ if and only if $g|_W \equiv 0$ and $(f - lg)|_W \equiv 0$, so $h(f, g)$ is invariant under equivalence of systems. Define the \textbf{order} $o(f, g)$ of a mixed system by considering all pairs equivalent to $(f, g)$. For each such pair $(f', g')$ (obtained by first allowing $f \mapsto f - lg$ and then applying a change of variables $\tau \in \mathrm{GL}_n(K)$), count the distinct variables occurring in either form. The order is the minimum of these counts.}

For any subspace $W \subset K^n$ such that $g|_W \equiv 0$ as a polynomial identity, the condition $(f|_W)|_U \equiv 0$ on a subspace $U \subset W$ implies $f|_U \equiv g|_U \equiv 0$. Hence $\operatorname{codim}_{K^n}(W) + \operatorname{codim}_W(U) = \operatorname{codim}_{K^n}(U) \ge h(f, g)$. Taking the minimum gives
\[
h(f|_W) \ge h(f, g) - \operatorname{codim}_{K^n}(W). \tag{2.9}
\]
Similarly, if $W \subset K^n$ is a subspace of codimension $d$, then for a single form $P$ we have $h(P|_W) \ge h(P) - d$.

\Needspace{4\baselineskip}\textbf{Proposition 2.4 (Three lower bounds for the heights of the reduced system modulo $5$).}\quad{}Fix the weight vector $(\alpha, \beta) = \left(\frac{19}{6}, \frac{9}{4}\right) \in P_{14}$. It lies on the boundary edge $3\alpha + 2\beta = 14$ and satisfies $\alpha > 3$, $\beta > 2$ and $\alpha + \beta = \frac{65}{12} > 5$. Let $(F^*, G^*) \in \mathbb{Z}_5[x_1, \dots, x_{14}]^2$ be an $(\alpha, \beta)$-reduced integral system, and denote its reduction modulo $5$ by $(f, g) := (F^*, G^*) \bmod 5 \in \mathbb{F}_5[x_1, \dots, x_{14}]^2$. Then
\[
h(g) \ge 3,\qquad h(f - lg) \ge 4\ \ \big(\forall l \in (\mathbb{F}_5^{14})^*\big),\qquad h(f, g) \ge 6. \tag{2.10}
\]

\textbf{Proof.}\quad{}We first show that every change of basis modulo $5$ given by $\bar{\tau} \in \mathrm{GL}_{14}(\mathbb{F}_5)$ lifts to a unimodular matrix $\tau_0 \in \mathrm{GL}_{14}(\mathbb{Z}_5)$. For each entry of $\bar{\tau}$, choose a representative in $\{0, 1, 2, 3, 4\} \subset \mathbb{Z}_5$ to form a matrix $\tau_0 \in M_{14}(\mathbb{Z}_5)$. Then $\det \tau_0 \equiv \det \bar{\tau} \not\equiv 0 \pmod 5$, so $\det \tau_0 \in \mathbb{Z}_5^\times$, that is, $\tau_0 \in \mathrm{GL}_{14}(\mathbb{Z}_5)$ and $v_5(\det \tau_0) = 0$. Similarly, any linear form modulo $5$, say $l \in (\mathbb{F}_5^{14})^*$, lifts coefficient by coefficient to an integral linear form $L \in \mathbb{Z}_5[x_1, \dots, x_{14}]$. Put $D_s := \operatorname{diag}(\underbrace{5, \dots, 5}_{s}, 1, \dots, 1) \in M_{14}(\mathbb{Z}_5)$. Then $v_5(\det(\tau_0 D_s)) = s$.

\entry{1.5}{1.}{If $h(g) \le 2$, there exists $\bar{\tau} \in \mathrm{GL}_{14}(\mathbb{F}_5)$ such that $g(\bar{\tau}x)$ vanishes identically as a polynomial on $x_1 = x_2 = 0$, that is, $G^*(\tau_0 x) \equiv x_1 L_1 + x_2 L_2 \pmod 5$. Set $\tau := \tau_0 D_2$. Then every term of $G^*(\tau x)$ is divisible by $5$, so both forms $F' = F^*(\tau x),\ G' = 5^{-1}G^*(\tau x)$ have integral coefficients. The gain is $\beta - 2 = \frac{1}{4} > 0$, contradicting reducedness.}
\entry{1.5}{2.}{Suppose there exists $l \in (\mathbb{F}_5^{14})^*$ such that $h(f - lg) \le 3$. Lift $l$ to $L \in \mathbb{Z}_5[x]$ and choose $\bar{\tau} \in \mathrm{GL}_{14}(\mathbb{F}_5)$ (with lift $\tau_0 \in \mathrm{GL}_{14}(\mathbb{Z}_5)$) such that $(F^* - LG^*)(\tau_0 x) \equiv x_1 Q_1 + x_2 Q_2 + x_3 Q_3 \pmod 5$. Set $\tau := \tau_0 D_3$ and $L'(x) := -L(\tau x) \in \mathbb{Z}_5[x]$. Then $F' = 5^{-1}(F^*(\tau x) + L'(x)G^*(\tau x))$ and $G' = G^*(\tau x)$ both have integral coefficients, and the gain is $\alpha - 3 = \frac{1}{6} > 0$, a contradiction.}
\entry{1.5}{3.}{If $h(f, g) \le 5$, there exists $\bar{\tau} \in \mathrm{GL}_{14}(\mathbb{F}_5)$ (with lift $\tau_0 \in \mathrm{GL}_{14}(\mathbb{Z}_5)$) such that $f(\bar{\tau}x)$ and $g(\bar{\tau}x)$ both vanish identically on $x_1 = \dots = x_5 = 0$. Set $\tau := \tau_0 D_5$. Then $F' = 5^{-1}F^*(\tau x)$ and $G' = 5^{-1}G^*(\tau x)$ both have integral coefficients, and the gain is $\alpha + \beta - 5 = \frac{5}{12} > 0$, a contradiction. $\square$}

\Needspace{6\baselineskip}
\Heading{3. Basic lemmas for reduced systems over the field of five elements}

We establish the six lemmas over $\mathbb{F}_5$ needed in Section 4. A vector $x \in \mathbb{F}_5^m \setminus \{0\}$ is a \textbf{nonsingular zero} of a single form $P$ if $P(x) = 0$ and its gradient satisfies $\nabla P(x) \ne 0$. A vector $x \in \mathbb{F}_5^m \setminus \{0\}$ is a \textbf{nonsingular zero} of the mixed system $(f, g)$ (or a nonsingular zero of rank $2$) if $f(x) = g(x) = 0$ and the Jacobian matrix $\binom{\nabla f(x)}{\nabla g(x)}$ has rank $2$, that is, if $\nabla f(x)$ and $\nabla g(x)$ are linearly independent in $\mathbb{F}_5^m$. For an affine polynomial $P(y_1, \dots, y_d)$ satisfying $P(y^*) = 0$ and $\nabla P(y^*) \ne 0$, we likewise call $y^*$ a nonsingular zero of $P$.

\Subheading{Lemma 3.1 (Polynomial vanishing criteria, value sets of univariate cubics over $\mathbb{F}_5$, and classification of totally singular cubic forms)}

\entry{1.5}{1.}{\textbf{Polynomial vanishing criteria.}}
\entry{3.1500000000000004}{\textbullet}{(a) Suppose that $P \in \mathbb{F}_q[x_1, \dots, x_k]$ satisfies $\deg_{x_i} P < q$ in each variable (as it does, for example, if its total degree is $< q$). If $P$ vanishes everywhere on $\mathbb{F}_q^k$, then $P \equiv 0$ as a polynomial.}
\entry{3.1500000000000004}{\textbullet}{(b) Let $P \in \mathbb{F}_q[x_1, \dots, x_k]$ be homogeneous of total degree $d \le q$. If $P$ vanishes everywhere on $\mathbb{F}_q^k$, then $P \equiv 0$.}
\entry{1.5}{2.}{\textbf{Value sets of univariate cubics over $\mathbb{F}_5$.} Every univariate polynomial $g(s) \in \mathbb{F}_5[s]$ of degree exactly three takes, on $\mathbb{F}_5$, at least $3$ distinct values. In particular, if $\deg g = 3$ and $g(\mathbb{F}_5) \subset \{0, 2, 3\}$, then $g$ has a simple root in $\mathbb{F}_5$.}
\entry{1.5}{3.}{\textbf{Classification of totally singular cubic forms by their essential variables.} Let $C \in \mathbb{F}_q[x_1, \dots, x_d]$ be a cubic form, and denote the induced nondegenerate cubic form on the quotient $\mathbb{F}_q^d / R(C) \cong \mathbb{F}_q^{o(C)}$ by $\tilde{C}$. The form $C$ has only singular $\mathbb{F}_q$-zeros \textbf{if and only if} $o(C) \le 3$ and $\tilde{C}$ is anisotropic on $\mathbb{F}_q^{o(C)}$ (has no nontrivial zero). In this case $h(C) = o(C) \le 3$, and for $C$ the set of all $\mathbb{F}_q$-zeros is precisely the subspace of redundant directions $R(C)$. In particular, if $o(C) \ge 4$, then $C$ has a nonsingular $\mathbb{F}_q$-zero.}

\textbf{Proof.}\quad{}1. (a) We argue by induction on $k$. When $k = 1$, a nonzero univariate polynomial of degree $< q$ has at most $q - 1$ roots, so the given polynomial is identically zero. For $k \ge 2$, expand in $x_1$ to obtain $P = \sum_{j=0}^{q-1} x_1^j P_j(x_2, \dots, x_k)$. Fix any $(x_2, \dots, x_k) \in \mathbb{F}_q^{k-1}$. The case $k = 1$ gives $P_j(x_2, \dots, x_k) = 0$ for every coefficient, and the induction hypothesis gives $P_j \equiv 0$ for each coefficient polynomial.
(b) Again we induct on $k$. When $k = 1$, we have $P(1) = 0 \implies P \equiv 0$. For $k \ge 2$, expand $P(x_1, y) = \sum_{j=0}^d x_1^j P_{d-j}(y)$. Substituting $x_1 = 1, y = 0$ gives $P_0 = 0$, so $\deg_{x_1} P \le d - 1 < q$. For each $y \in \mathbb{F}_q^{k-1}$, the univariate polynomial $x_1 \mapsto P(x_1, y)$ is identically zero. Hence each $P_{d-j}$ vanishes everywhere on $\mathbb{F}_q^{k-1}$ and is identically zero by the induction hypothesis.

\entry{1.5}{2.}{Suppose to the contrary that a polynomial with $\deg g = 3$ satisfies $g(\mathbb{F}_5) \subset \{v_1, v_2\}$, where the two elements may be chosen arbitrarily. By the pigeonhole principle, some value $v \in \{v_1, v_2\}$ is attained on $\mathbb{F}_5$ at least $3$ times. Since $\deg(g - v) = 3$, the corresponding equation has at most $3$ roots. Hence $v$ is attained at exactly three distinct points $r_1, r_2, r_3 \in \mathbb{F}_5$, and we can write $g(s) - v = a(s - r_1)(s - r_2)(s - r_3)$ with $a \in \mathbb{F}_5^\times$. Denote the remaining two points by $\{r_4, r_5\} = \mathbb{F}_5 \setminus \{r_1, r_2, r_3\}$ and set $d := r_5 - r_4 \in \mathbb{F}_5^\times$. Under the affine change of variable $u = d^{-1}(s - r_4)$, we have $r_4 \mapsto 0$ and $r_5 \mapsto 1$, and $\{r_1, r_2, r_3\}$ maps bijectively onto $\{2, 3, 4\}$. Thus}
\[
g(r_4) - v = a d^3 (-2)(-3)(-4) = -24 a d^3 \equiv a d^3 \pmod 5,
\]
\[
g(r_5) - v = a d^3 (-1)(-2)(-3) = -6 a d^3 \equiv 4 a d^3 \pmod 5.
\]
Since $a d^3 \in \mathbb{F}_5^\times$, the values $g(r_4) - v$ and $g(r_5) - v$ are nonzero and distinct (their ratio is $1 : 4 \ne 1$). Thus $v, g(r_4), g(r_5)$ are three distinct values, a contradiction. The second assertion follows. If $g(\mathbb{F}_5) \subset \{0, 2, 3\}$ and $g$ has no root, then $g(\mathbb{F}_5) \subset \{2, 3\}$ has at most two elements, a contradiction. If $g$ has a root $s_0$ but no simple root, then $g(s) = a(s - s_0)^2(s - s_1)$. When $s_1 \ne s_0$, the root $s_1$ is simple. When $s_1 = s_0$, the equality $\gcd(3, 4) = 1$ implies that $s \mapsto a(s - s_0)^3$ is a bijection on $\mathbb{F}_5$, so it attains both values in $\{1, 4\}$, a contradiction.

\entry{1.5}{3.}{For every $v \in R(C)$ we have $C(x + v) = C(x)$ and $\nabla C(x + v) = \nabla C(x)$. Thus $C$ has a nonsingular zero if and only if the nondegenerate cubic form $\tilde{C}(y_1, \dots, y_s)$, where $s = o(C)$, has a nonsingular zero. If $\tilde{C}$ has a nontrivial zero $e_1$, choose a basis in which $\tilde{C} = y_1^2 L(y_2, \dots, y_s) + y_1 Q(y_2, \dots, y_s) + R(y_2, \dots, y_s)$. If $L \not\equiv 0$, then $e_1$ is already nonsingular. If $L \equiv 0$, nondegeneracy requires $y_1$ to occur explicitly, so $Q \not\equiv 0$. Over any finite field a nonzero quadratic form $Q$ is nonzero at some point $y^*$ (if a square term $c y_i^2$ occurs, take $e_i$, and if only cross terms occur, choose one such term $c y_i y_j$ and take $e_i + e_j$). Setting $y_1^* := -R(y^*)/Q(y^*)$ gives $\tilde{C}(y_1^*, y^*) = 0$ and $\partial_{y_1}\tilde{C}(y_1^*, y^*) = Q(y^*) \ne 0$. Thus $\tilde{C}$ is totally singular if and only if $\tilde{C}$ is anisotropic. By Warning's theorem, anisotropy forces $s = o(C) \le 3$. Finally, if $\tilde{C}$ is anisotropic, then $\{C = 0\} = R(C)$, and every subspace on which $C$ vanishes identically lies in $R(C)$. Hence $h(C) = \operatorname{codim} R(C) = o(C)$. $\square$}

\Subheading{Lemma 3.2 (Nonsingular zeros off a hyperplane for cubic forms over $\mathbb{F}_5$)}

Let $F \in \mathbb{F}_5[x_2, \dots, x_m]$ be a cubic form satisfying $h(F) \ge 3$ and $o(F) \ge 4$, and let $L \in (\mathbb{F}_5^{m-1})^*$ be a nonzero linear form (choose coordinates so that $L = x_2$). Then $F$ has a nonsingular zero satisfying $L(x) \ne 0$ over $\mathbb{F}_5$.

\textbf{Proof.}\quad{}(Lewis and Schuur \hyperlink{ref6}{[6, p. 299, Theorem 3]} showed that when $q \ge 5$, a nondegenerate cubic form over $\mathbb{F}_q$ of order at least $4$ has a nonsingular zero outside any prescribed hyperplane. Under our hypotheses $h(F) \ge 3$ and $o(F) \ge 4$, their result applies after redundant coordinates are removed if the hyperplane descends to the quotient. If $L$ is nonzero in a redundant direction, one can translate along that direction. We give a complete independent proof.) First consider the subspace of redundant directions $R(F) \subset \mathbb{F}_5^{m-1}$.
\entry{1.5}{\textbullet}{If $R(F) \not\subset \ker L$, choose $v \in R(F)$ with $L(v) = 1$. Since $o(F) \ge 4$, Lemma 3.1(3) gives a nonsingular zero of $F$, say $a$. Choose $t \in \mathbb{F}_5$ so that $L(a + tv) = L(a) + t \ne 0$. Then $a + tv$ is still a nonsingular zero of $F$ and satisfies $L \ne 0$.}
\entry{1.5}{\textbullet}{If $R(F) \subset \ker L$, both $F$ and $L$ descend naturally to the quotient $\mathbb{F}_5^{m-1}/R(F) \cong \mathbb{F}_5^{o(F)}$. Whenever $F|_W \equiv 0$ on a subspace $W$, we also have $F|_{W + R(F)} \equiv 0$. Passing to the quotient therefore preserves $h(\tilde{F}) = h(F) \ge 3$, $o(\tilde{F}) = o(F) \ge 4$, and the existence of nonsingular zeros with $L \ne 0$. We may thus assume that $F$ is \textbf{nondegenerate} ($R(F) = \{0\}$ and $m - 1 = o(F) \ge 4$) and that $L = x_2$.}

Put $\delta := \deg_{x_2} F$. Since $e_2 \notin R(F) = \{0\}$, we have $\delta \in \{1, 2, 3\}$.
\entry{1.5}{\textbullet}{\textbf{$\delta = 2$.} Write $F = x_2^2 L_1(y) + x_2 Q_1(y) + C_1(y)$ with $L_1 \not\equiv 0$. Then $e_2 = (1, 0, \dots, 0)$ satisfies $F(e_2) = 0$, $x_2 = 1$, and $\nabla_y F(e_2) = \nabla L_1 \ne 0$.}
\entry{1.5}{\textbullet}{\textbf{$\delta = 1$.} Write $F = x_2 f_2(y) + f_3(y)$, where $f_2 \not\equiv 0$ by $\delta = 1$ and $f_3 \not\equiv 0$ since otherwise $h(F) \le 1 < 3$. The product $f_2 f_3$ is a nonzero homogeneous polynomial of degree $5$. By Lemma 3.1(1b) there exists $y^*$ with $f_2(y^*)f_3(y^*) \ne 0$. Set $x_2^* := -f_3(y^*)/f_2(y^*) \ne 0$. Then $F(x_2^*, y^*) = 0$ and $\partial_{x_2} F(x_2^*, y^*) = f_2(y^*) \ne 0$.}
\entry{1.5}{\textbullet}{\textbf{$\delta = 3$.} We have $c := F(1, 0, \dots, 0) \ne 0$. Denote the hyperplane restriction by $F_0(x_3, \dots, x_m) := F(0, x_3, \dots, x_m)$. Then $h(F_0) \ge h(F) - 1 \ge 2$. Suppose to the contrary that $F$ has no nonsingular zero with $x_2 \ne 0$. Each of the following two cases gives a contradiction.}
\entry{2.6}{\textbullet}{\textbf{Subcase 3a ($F_0$ has a nonsingular zero $e_3$).} Choose a basis of $\{x_2 = 0\}$ containing $e_3$ and write}
\[
F(x_2, x_3, y) = c x_2^3 + x_3^2 u(x_2, y) + x_3 v(x_2, y) + G_0(x_2, y).
\]
\follow{2.2}{Since $e_3$ is a nonsingular zero of $F_0$, we have $u(0, y) \not\equiv 0$. Thus the linear forms $x_2$ and $u(x_2, y)$ are independent. By an invertible linear change fixing $x_2, x_3$, take $u(x_2, y)$ as a new coordinate $z_1$ and denote the remaining coordinates by $y'$. Expand $v(x_2, z_1, y')$ in $z_1$ as $z_1 \tilde{L}(x_2, z_1, y') + v_0(x_2, y')$. If $v_0 \not\equiv 0$, then $v_0(1, y')$ is a nonzero polynomial of degree $\le 2 < 5$. By Lemma 3.1(1a), choose $y'^*$ with $v_0(1, y'^*) \ne 0$. Setting $x_2 = 1, z_1 = 0$ and solving the resulting linear equation for $x_3^*$ gives a nonsingular zero with $\partial_{x_3} F = v_0(1, y'^*) \ne 0$, a contradiction. Hence $v_0 \equiv 0$, that is, $z_1 \mid v$. Since the characteristic is $5 \ne 2$, we can complete the square by the invertible substitution $x'_3 := x_3 + \frac{1}{2}\tilde{L}(x_2, z_1, y')$ to obtain}
\[
F = (x'_3)^2 z_1 + G(x_2, z_1, y').
\]
\follow{2.2}{Set $x_2 = 1, z_1 = 1$ and write $P(y') := G(1, 1, y')$. For any $y'$, if $P(y') \in \{1, 4\}$, then $-P(y') \in \{1, 4\} = (\mathbb{F}_5^\times)^2$. Choosing $x'_3 \in \mathbb{F}_5^\times$ with $(x'_3)^2 = -P(y')$ gives $F = 0$ and $\partial_{x'_3} F = 2x'_3 \ne 0$, a contradiction. Thus $P(y') \in \{0, 2, 3\}$. If $P(y') = 0$, taking $x'_3 = 0$ gives $F = 0$, and the assumption that there is no nonsingular zero outside the hyperplane $x_2 = 0$ forces $\nabla_{y'} P(y') = 0$. Thus for every vector $y_0$ the univariate polynomial $g(s) := P(s y_0) = G(1, 1, s y_0)$ satisfies $g(\mathbb{F}_5) \subset \{0, 2, 3\}$ and has no simple root (if $g(s_0) = 0$, then $g'(s_0) = y_0 \cdot \nabla_{y'} P(s_0 y_0) = 0$). By Lemma 3.1(2), $\deg g \le 2$, so the coefficient of $s^3$ satisfies $G(0, 0, y_0) = 0$. Since $y_0$ was arbitrary, Lemma 3.1(1b) gives $G(0, 0, y') \equiv 0$. Consequently $x_2 = z_1 = 0 \implies F = 0$, which implies $h(F) \le 2 < 3$, a contradiction.}
\entry{2.6}{\textbullet}{\textbf{Subcase 3b ($F_0$ has only singular $\mathbb{F}_5$-zeros).} By Lemma 3.1(3) and $h(F_0) \ge 2$, we have $s := o(F_0) = h(F_0) \in \{2, 3\}$. Choose a decomposition $\{x_2 = 0\} = V_1 \oplus R(F_0)$ with coordinates $y = (y_1, \dots, y_s)$ and $w = (w_1, \dots, w_b)$, where $b = (m - 2) - s \ge 0$, so that $F_0(y, w) = \tilde{F}_0(y)$ is an anisotropic cubic form in $s$ variables.}
\entry{3.7}{\textbullet}{If $b = 0$, then $F_0$ has no nontrivial zero. By Lemma 3.1(3), since $o(F) \ge 4$, the form $F$ has a nonsingular zero. Its $x_2$-coordinate must be nonzero, a contradiction.}
\entry{3.7}{\textbullet}{If $b \ge 1$, then $F(0, y, w) = \tilde{F}_0(y)$ is independent of $w$. Hence every term involving $w$ is divisible by $x_2$, and we may write}
\[
F(x_2, y, w) = x_2 q_w(w) + x_2 \sum_{j=1}^b w_j L_j(x_2, y) + \tilde{F}_0(y) + x_2 \tilde{Q}(x_2, y).
\]
\follow{3.3000000000000003}{If $q_w \equiv 0$, nondegeneracy of $F$ requires $w_1$ to occur explicitly in $F$. Hence $L_1(x_2, y) \not\equiv 0$, so $L_1(1, y)$ is not identically zero. Choose $y^*$ with $L_1(1, y^*) \ne 0$. Setting $x_2 = 1, w_2 = \dots = w_b = 0$ and solving the linear equation for $w_1^*$ gives a nonsingular zero with $\partial_{w_1} F = L_1(1, y^*) \ne 0$, a contradiction.}
\follow{3.3000000000000003}{If $q_w \not\equiv 0$, Lemma 3.1(1b) gives $v_1 \in R(F_0)$ with $\alpha := q_w(v_1) \ne 0$. Choose a basis of $R(F_0)$ in which $v_1$ corresponds to the coordinate $w_1$. Set $x_2 = 1, w_2 = \dots = w_b = 0$ and complete the square in $w_1$ (writing $w'_1 := w_1 + \frac{1}{2\alpha}L_1(1, y)$) to obtain}
\[
F(1, y, w_1, 0, \dots, 0) = \alpha (w'_1)^2 + P(y),\qquad P(y) := \tilde{F}_0(y) + \tilde{Q}(1, y) - \frac{1}{4\alpha}L_1(1, y)^2.
\]
\follow{3.3000000000000003}{Take any nonzero vector $y_0 \in \mathbb{F}_5^s$. Since $\tilde{F}_0$ is anisotropic, $\tilde{F}_0(y_0) \ne 0$, so $g(t) := -\alpha^{-1}P(t y_0)$ is a univariate polynomial of degree exactly three. If $g(t) \in \{1, 4\}$, take $w'_1 = \sqrt{g(t)} \ne 0$ to obtain $F = 0$ and $\partial_{w_1} F = 2\alpha w'_1 \ne 0$, a contradiction. Hence $g(\mathbb{F}_5) \subset \{0, 2, 3\}$. If $g(t_0) = 0$, setting $w'_1 = 0$ (that is, $w_1^* = -\frac{1}{2\alpha}L_1(1, t_0 y_0)$) gives a zero of $F$ with $x_2 = 1$. At this point $\partial_{w_1} F = 2\alpha w'_1 = 0$, and the assumption that there are no nonsingular zeros outside the hyperplane $x_2 = 0$ forces $\nabla_y F = 0$. The chain rule gives $\nabla_y P(t_0 y_0) = \nabla_y F + (\partial_{w_1} F)\nabla_y w_1^* = 0$, so $g'(t_0) = -\alpha^{-1} y_0 \cdot \nabla_y P(t_0 y_0) = 0$. Thus $g$ has no simple root, contrary to Lemma 3.1(2). $\square$}

\Subheading{Lemma 3.3 (Quadratic forms over $\mathbb{F}_5$ and cubic forms vanishing on the elliptic quadric $Q_2^-(\mathbb{F}_5)$)}

\entry{1.5}{1.}{Let $g_2(z_1, \dots, z_{r_2})$ be a nondegenerate quadratic form over $\mathbb{F}_5$ of rank $r_2 \ge 3$. If a quadratic form $q \in \mathbb{F}_5[z_1, \dots, z_{r_2}]$ vanishes everywhere on $\{z \in \mathbb{F}_5^{r_2} : g_2(z) = 0\}$, then there exists $\lambda \in \mathbb{F}_5$ such that $q = \lambda g_2$.}
\entry{1.5}{2.}{Let $g(z_1, z_2, z_3, z_4) = z_1 z_2 + z_3^2 - 2 z_4^2 \in \mathbb{F}_5[z_1, z_2, z_3, z_4]$ be the quaternary elliptic quadratic form, and write $Q_2^-(\mathbb{F}_5) := \{z \in \mathbb{F}_5^4 \setminus \{0\} : g(z) = 0\}$. If a cubic form $c \in \mathbb{F}_5[z_1, z_2, z_3, z_4]$ vanishes everywhere on $Q_2^-(\mathbb{F}_5)$, then $g(z)$ divides $c(z)$.}

\textbf{Proof.}\quad{}1. Since $r_2 \ge 3 > 2$, Warning's theorem implies that $g_2$ is isotropic over $\mathbb{F}_5$. Up to isometry we can therefore write $g_2(z) = z_1 z_2 + \tilde{g}(z')$, where $z' = (z_3, \dots, z_{r_2})$ and $\tilde{g}$ is a nondegenerate quadratic form in $r_2 - 2 \ge 1$ variables. Since $e_1, e_2$ are zeros of $g_2$, the form $q$ contains no $z_1^2, z_2^2$ terms. Denote the coefficient of $z_1 z_2$ by $\lambda$ and set $q' := q - \lambda g_2 = z_1 L_1(z') + z_2 L_2(z') + \hat{q}(z')$. For any $z' \in \mathbb{F}_5^{r_2-2}$ and any $t \in \mathbb{F}_5^\times$, substitute the zero of $g_2$ given by $(t, -t^{-1}\tilde{g}(z'), z')$ and multiply by $t$ to obtain
\[
t^2 L_1(z') + t \hat{q}(z') - \tilde{g}(z') L_2(z') = 0 \qquad (\forall t \in \mathbb{F}_5^\times).
\]
For each fixed $z'$, this polynomial in $t$ of degree $\le 2$ has $4 > 2$ distinct roots, so all its coefficients vanish. Thus $L_1(z') = \hat{q}(z') = \tilde{g}(z')L_2(z') = 0$. Since the total degrees of $L_1, \hat{q}, \tilde{g} L_2$ are respectively $\le 1, 2, 3 < 5$, Lemma 3.1(1a) gives $L_1 \equiv \hat{q} \equiv \tilde{g} L_2 \equiv 0$. Since $\tilde{g} \not\equiv 0$ and the polynomial ring is an integral domain, $L_2 \equiv 0$ and hence $q' \equiv 0$.

\entry{1.5}{2.}{Working modulo $g$ and repeatedly substituting $-(z_3^2 - 2 z_4^2)$ for $z_1 z_2$, we obtain the congruent cubic form}
\[
c'(z) = a_1 z_1^3 + a_2 z_2^3 + z_1^2 L_1(z_3, z_4) + z_2^2 L_2(z_3, z_4) + z_1 Q_1(z_3, z_4) + z_2 Q_2(z_3, z_4) + C_3(z_3, z_4),
\]
which also vanishes everywhere on $Q_2^-(\mathbb{F}_5)$. Substituting $e_1, e_2$ gives $a_1 = a_2 = 0$. Since $2$ is a nonsquare modulo $5$, every $(z_3, z_4) \ne (0, 0)$ satisfies $u := z_3^2 - 2 z_4^2 \in \mathbb{F}_5^\times$. Substituting the zero $(t, -t^{-1}u, z_3, z_4)$ with $t \in \mathbb{F}_5^\times$, using $t^{-2} = t^2$, and multiplying both sides by $t$ gives
\[
t^3(L_1 + u^2 L_2) + t^2 Q_1 + t C_3 - u Q_2 = 0 \qquad (\forall t \in \mathbb{F}_5^\times).
\]
This polynomial in $t$ of degree $\le 3$ vanishes on $\mathbb{F}_5^\times$ and hence has $4 > 3$ roots. All four coefficients therefore vanish, giving $Q_1 = Q_2 = C_3 = 0$ and $L_1 + u^2 L_2 = 0$ for every $(z_3, z_4) \ne (0, 0)$. Lemma 3.1(1b) gives $Q_1 \equiv Q_2 \equiv C_3 \equiv 0$. Write $L_1 = \alpha z_3 + \beta z_4$ and $L_2 = \gamma z_3 + \delta z_4$. Taking $(z_3, z_4)$ successively equal to $(1, 0)$ (where $u^2 = 1$), $(0, 1)$ (where $u^2 = 4$), $(1, 1)$ (where $u^2 = 1$), and $(1, 2)$ (where $u^2 = 4$) gives, respectively,
\[
\alpha + \gamma = 0,\quad \beta + 4\delta = 0,\quad (\alpha + \beta) + (\gamma + \delta) = 0,\quad (\alpha + 2\beta) + 4(\gamma + 2\delta) = 0.
\]
The first and third equations give $\beta + \delta = 0$, which together with the second gives $3\delta = 0 \implies \beta = \delta = 0$. Substituting back into the fourth gives $\alpha + 4\gamma = 0$, which together with the first gives $3\gamma = 0 \implies \alpha = \gamma = 0$. Hence $c' \equiv 0$, that is, $g \mid c$. $\square$

\Subheading{Lemma 3.4 (Generalized translated cones and ternary norm forms for polynomials with irreducible binary cubic leading form over $\mathbb{F}_5$)}

Let $B_3(w_1, w_2) \in \mathbb{F}_5[w_1, w_2]$ be a binary cubic form irreducible over $\mathbb{F}_5$. Put $c_0 := B_3(1, 0) \in \mathbb{F}_5^\times$, and let $\alpha_0 \in \mathbb{F}_{5^3} \setminus \mathbb{F}_5$ be a root of the irreducible cubic polynomial $c_0^{-1}B_3(T, 1) \in \mathbb{F}_5[T]$. The finite field extension $\mathbb{F}_{5^3}/\mathbb{F}_5$ is a separable Galois extension whose Galois group is generated by the Frobenius automorphism $\sigma(u) = u^5$. Hence $B_3$ factors over $\mathbb{F}_{5^3}$ as a scalar multiple of the product of three conjugate linear forms,
\[
B_3(w_1, w_2) = c_0 \prod_{j=0}^2 \big(w_1 - \sigma^j(\alpha_0)w_2\big) = c_0 \cdot \mathrm{Nm}_{\mathbb{F}_{5^3}/\mathbb{F}_5}(a_1 w_1 + a_2 w_2),
\]
where $a_1 := 1$ and $a_2 := -\alpha_0$ are linearly independent over $\mathbb{F}_5$. Adjoin $a_3 := \alpha_0^2$ so that $\{a_1, a_2, a_3\}$ is a basis of $\mathbb{F}_{5^3}/\mathbb{F}_5$, and fix the anisotropic ternary norm form
\[
\Phi(w_1, w_2, w_3) := c_0 \cdot \mathrm{Nm}_{\mathbb{F}_{5^3}/\mathbb{F}_5}(a_1 w_1 + a_2 w_2 + a_3 w_3) \in \mathbb{F}_5[w_1, w_2, w_3].
\]
Now consider the polynomial $P(w_1, w_2) = B_3(w_1, w_2) + Q_2(w_1, w_2) + L_1(w_1, w_2) + C_0 \in \mathbb{F}_5[w_1, w_2]$, where $Q_2, L_1, C_0$ are the homogeneous components of degrees $2, 1, 0$, respectively. Suppose that in $\mathbb{F}_5^2$ it has \textbf{no nonsingular zero}. Then the following assertions hold.
\entry{1.5}{1.}{There is a unique triple $(\alpha, \beta, \gamma) \in \mathbb{F}_5^3$ for which the following identity holds in the polynomial ring $\mathbb{F}_5[w_1, w_2]$.}
\[
P(w_1, w_2) \equiv \Phi(w_1 - \alpha,\ w_2 - \beta,\ \gamma).
\]
\follow{1.6500000000000001}{(Geometrically, $\gamma = 0$ gives three conjugate lines concurrent at $(\alpha, \beta) \in \mathbb{F}_5^2$, forming the translated cone $B_3(w_1 - \alpha, w_2 - \beta)$. The case $\gamma \ne 0$ gives a conjugate triangle formed by three nonconcurrent conjugate lines, that is, an affine section of the ternary norm form with no zeros at all in $\mathbb{F}_5^2$.)}
\entry{1.5}{2.}{Let $V_2$ be the space of homogeneous binary quadratic forms in $\mathbb{F}_5[w_1, w_2]$. This space has dimension $3$. Sending $(\alpha, \beta, \gamma) \in \mathbb{F}_5^3$ to the homogeneous quadratic component of $\Phi(w_1 - \alpha, w_2 - \beta, \gamma)$, denoted by $Q_2$, defines a map $\Psi : \mathbb{F}_5^3 \to V_2$ that is a linear isomorphism over $\mathbb{F}_5$.}

\textbf{Proof.}\quad{}1. Homogenizing $P$ gives the projective cubic curve in $\mathbb{P}^2_{\mathbb{F}_5}$ defined by $C : \widehat{P}(w_0, w_1, w_2) = B_3(w_1, w_2) + w_0 Q_2 + w_0^2 L_1 + w_0^3 C_0 = 0$. Since $B_3$ is irreducible over $\mathbb{F}_5$, we have $C(\mathbb{F}_5) \cap \{w_0 = 0\} = \emptyset$ (so all rational points of $C$ over $\mathbb{F}_5$ lie in the affine chart $w_0 = 1$). Moreover, $\widehat{P}$ is irreducible over $\mathbb{F}_5$, since otherwise setting $w_0 = 0$ would induce a nontrivial factorization of $B_3$ over $\mathbb{F}_5$. If $[1 : w_1^* : w_2^*] \in C(\mathbb{F}_5)$ is a smooth point of $C$, Euler's identity $w_0 \partial_{w_0}\widehat{P} + w_1 \partial_{w_1}\widehat{P} + w_2 \partial_{w_2}\widehat{P} = 3\widehat{P} = 0$ shows that $\partial_{w_1}P$ and $\partial_{w_2}P$ cannot both vanish there. Otherwise $\partial_{w_0}\widehat{P}$ would vanish as well, contradicting smoothness. Thus $(w_1^*, w_2^*)$ must be a nonsingular zero of $P$ over $\mathbb{F}_5$.

We first rule out the possibility that $\widehat{P}$ is absolutely irreducible, i.e., irreducible in $\overline{\mathbb{F}}_5[w_0, w_1, w_2]$.
\entry{1.5}{\textbullet}{\textbf{Suppose that $C$ has a singular point over $\overline{\mathbb{F}}_5$.} We claim that the singular locus of $C$ in $\mathbb{P}^2(\overline{\mathbb{F}}_5)$ consists of \textbf{at most one singular point}. Indeed, if there were two distinct singular points $Q_1 \ne Q_2 \in C(\overline{\mathbb{F}}_5)$, we could choose projective coordinates over $\overline{\mathbb{F}}_5$, say $(u_0, u_1, u_2)$, such that $Q_1 = [1:0:0]$ and $Q_2 = [0:1:0]$ and the line $L_{12}$ joining them is given by $u_2 = 0$. Since $Q_1$ is singular, the restriction $\widehat{P}(u_0, u_1, 0)$ is divisible by $u_1^2$. Similarly, since $Q_2$ is singular, the restriction is also divisible by $u_0^2$. The total intersection multiplicity of the line through the two singular points with the curve is at least $2 + 2 = 4 > 3$. Hence the homogeneous cubic satisfies $\widehat{P}(u_0, u_1, 0) \equiv 0$, so $u_2 \mid \widehat{P}$, contradicting the absolute irreducibility of $\widehat{P}$.}
\follow{1.1}{Thus $C$ has a unique singular point $Q \in C(\overline{\mathbb{F}}_5)$. Since $\widehat{P}$ has coefficients in $\mathbb{F}_5$ and the extension $\overline{\mathbb{F}}_5/\mathbb{F}_5$ is separable, the Galois group $\mathrm{Gal}(\overline{\mathbb{F}}_5/\mathbb{F}_5)$ preserves the set of singular points. By uniqueness, $Q$ is fixed by every Galois automorphism, so $Q \in C(\mathbb{F}_5)$. Choose projective coordinates over $\mathbb{F}_5$, say $(u_0, u_1, u_2)$, such that $Q = [1:0:0]$. Singularity then gives}
\[
\widehat{P}(u_0, u_1, u_2) = u_0 q_*(u_1, u_2) + c_*(u_1, u_2),
\]
\follow{1.1}{where $q_*$ is quadratic and $c_*$ is cubic. Absolute irreducibility forces $q_* \not\equiv 0$, since otherwise $c_*$ would split into three linear factors over $\overline{\mathbb{F}}_5$. The projective line $\mathbb{P}^1(\mathbb{F}_5)$ has $6$ points $[u_1 : u_2]$. Among these, the form $q_*$ vanishes at no more than $2$ points. For each of the remaining points, of which there are at least $6 - 2 = 4$, we have $q_*(u_1, u_2) \ne 0$, and the projective point}
\[
R_{[u_1:u_2]} := \big[-c_*(u_1, u_2) : u_1 q_*(u_1, u_2) : u_2 q_*(u_1, u_2)\big] \in \mathbb{P}^2(\mathbb{F}_5)
\]
\follow{1.1}{satisfies $\widehat{P}(R_{[u_1:u_2]}) = 0$ and $\partial_{u_0}\widehat{P}(R_{[u_1:u_2]}) = q_*(u_1 q_*, u_2 q_*) = q_*(u_1, u_2)^3 \ne 0$. It is therefore a smooth point of $C$ over $\mathbb{F}_5$ (necessarily in the chart $w_0 = 1$), giving a nonsingular zero of $P$ over $\mathbb{F}_5$, a contradiction.}
\entry{1.5}{\textbullet}{\textbf{Suppose that $C$ is everywhere smooth over $\overline{\mathbb{F}}_5$.} Then $C$ is a smooth, projective, geometrically irreducible plane cubic over $\mathbb{F}_5$. By the genus formula for smooth plane curves (The Stacks Project \hyperlink{ref10}{[10]}, Section 53.9, Tag 0BYA), its genus is $g = \frac{(3-1)(3-2)}{2} = 1$. The \textbf{Hasse--Weil bound} (Weil \hyperlink{ref13}{[13]}, see also Schmidt \hyperlink{ref7}{[7]}) requires no prior assumption of a rational point. Applying it with $q = 5,\ g = 1$ gives}
\[
\#C(\mathbb{F}_5) \ge 5 + 1 - 2\sqrt{5} = 6 - \sqrt{20} > 6 - 4.5 = 1.5,
\]
\follow{1.1}{so there are at least $2$ rational points over $\mathbb{F}_5$. Since the leading form $B_3$ is irreducible, the line at infinity $w_0 = 0$ contains no $\mathbb{F}_5$-rational point of the curve. Thus each of these points is smooth and lies in the affine chart $w_0 = 1$, giving a nonsingular zero of $P$ over $\mathbb{F}_5$, a contradiction.}

Thus $\widehat{P}$ must be reducible in $\overline{\mathbb{F}}_5[w_0, w_1, w_2]$. Factor $\widehat{P}$ into irreducibles over $\overline{\mathbb{F}}_5$. The group $\mathrm{Gal}(\overline{\mathbb{F}}_5/\mathbb{F}_5)$ permutes the irreducible factors up to nonzero scalars, and this action must be transitive. Otherwise the normalized product of the factors in any proper orbit would have coefficients fixed by the Galois group. By separability over finite fields, these coefficients would lie in $\mathbb{F}_5$, giving a nontrivial factorization of $\widehat{P}$ over $\mathbb{F}_5$, a contradiction. Since $\deg \widehat{P} = 3$ is prime, the irreducible factors must be three conjugate linear forms of degree $1$. Each normalized factor is fixed by $\sigma^3$ and hence has coefficients in $\mathbb{F}_{5^3}$. Thus there exist $c \in \mathbb{F}_5^\times$ and a linear form $\mathcal{L} = a'_1 w_1 + a'_2 w_2 + a'_0 w_0 \in \mathbb{F}_{5^3}[w_0, w_1, w_2]$ such that
\[
\widehat{P}(w_0, w_1, w_2) = c \cdot \mathcal{L} \cdot \mathcal{L}^\sigma \cdot \mathcal{L}^{\sigma^2}.
\]
There are two geometric cases. If the three conjugate lines $\mathcal{L} = 0, \mathcal{L}^\sigma = 0, \mathcal{L}^{\sigma^2} = 0$ are concurrent in $\mathbb{P}^2(\mathbb{F}_{5^3})$, their unique common point is fixed by $\sigma$ and hence lies in $\mathbb{P}^2(\mathbb{F}_5)$. This corresponds to $a'_0 \in \mathbb{F}_5 a'_1 + \mathbb{F}_5 a'_2$. If the three conjugate lines are not concurrent, their coefficient matrix has full rank. They meet pairwise in three conjugate $\mathbb{F}_{5^3}$-points, and their union contains no rational point in $\mathbb{P}^2(\mathbb{F}_5)$. This corresponds to $a'_0 \notin \mathbb{F}_5 a'_1 + \mathbb{F}_5 a'_2$. In either case, setting $w_0 = 0$ and comparing the two sides gives
\[
c \prod_{j=0}^2 \big(\sigma^j(a'_1)w_1 + \sigma^j(a'_2)w_2\big) = B_3(w_1, w_2) = c_0 \prod_{j=0}^2 \big(\sigma^j(a_1)w_1 + \sigma^j(a_2)w_2\big).
\]
By unique factorization in $\mathbb{F}_{5^3}[w_1, w_2]$, after choosing a suitable conjugate $\mathcal{L}^{\sigma^j}$ in place of $\mathcal{L}$, we can find $\rho \in \mathbb{F}_{5^3}^\times$ such that $(a'_1, a'_2) = \rho(a_1, a_2)$, whence $c \cdot \mathrm{Nm}_{\mathbb{F}_{5^3}/\mathbb{F}_5}(\rho) = c_0$. Put $a_0 := \rho^{-1}a'_0 \in \mathbb{F}_{5^3}$. Then $\widehat{P}(w_0, w_1, w_2) = c_0 \cdot \mathrm{Nm}_{\mathbb{F}_{5^3}/\mathbb{F}_5}(a_1 w_1 + a_2 w_2 + a_0 w_0)$. Write $a_0$ uniquely in the basis $\{a_1, a_2, a_3\}$ as
\[
a_0 = -\alpha a_1 - \beta a_2 + \gamma a_3 \qquad (\alpha, \beta, \gamma \in \mathbb{F}_5),
\]
and set $w_0 = 1$. This gives $P(w_1, w_2) = \Phi(w_1 - \alpha, w_2 - \beta, \gamma)$, where $\gamma = 0$ corresponds precisely to concurrent conjugate lines and $\gamma \ne 0$ precisely to nonconcurrent conjugate lines.

\entry{1.5}{2.}{We now prove that $\Psi : \mathbb{F}_5^3 \xrightarrow{\sim} V_2$ is a linear isomorphism. This will also establish the uniqueness of $(\alpha, \beta, \gamma)$ in part 1. Put $\eta := -\alpha a_1 - \beta a_2 + \gamma a_3 \in \mathbb{F}_{5^3}$ and $X := a_1 w_1 + a_2 w_2 = w_1 - \alpha_0 w_2$. Expanding $c_0 \cdot \mathrm{Nm}_{\mathbb{F}_{5^3}/\mathbb{F}_5}(X + w_0 \eta)$ and taking the coefficient of $w_0$ gives}
\[
Q_2(w_1, w_2) = c_0\Big(\eta\,\sigma(X)\sigma^2(X) + \sigma(\eta)\,X\sigma^2(X) + \sigma^2(\eta)\,X\sigma(X)\Big),
\]
which is clearly linear in $\eta$ and hence in $(\alpha, \beta, \gamma)$ over $\mathbb{F}_5$, defining the map $\Psi : \mathbb{F}_5^3 \to V_2$. For every $(w_1, w_2) \in \mathbb{F}_5^2 \setminus \{(0, 0)\}$, we have $X(w_1, w_2) \in \mathbb{F}_{5^3}^\times$ and $B_3(w_1, w_2) = c_0 X\sigma(X)\sigma^2(X) \in \mathbb{F}_5^\times$. Factoring out $B_3$ gives
\[
Q_2(w_1, w_2) = B_3(w_1, w_2) \cdot \mathrm{Tr}_{\mathbb{F}_{5^3}/\mathbb{F}_5}\!\left(\frac{\eta}{w_1 - \alpha_0 w_2}\right).
\]
Since $\dim_{\mathbb{F}_5}\mathbb{F}_5^3 = 3 = \dim_{\mathbb{F}_5} V_2$, it suffices to prove that $\Psi$ is injective. Suppose that $Q_2 \equiv 0$. Substituting $(w_1, w_2) = (0, 1), (1, 1), (2, 1)$ in turn (all three points are nonzero, so $B_3 \ne 0$) gives
\[
\mathrm{Tr}_{\mathbb{F}_{5^3}/\mathbb{F}_5}\!\big(\eta \cdot (t - \alpha_0)^{-1}\big) = 0 \qquad (t = 0, 1, 2).
\]
We first show that $\{(t - \alpha_0)^{-1} : t = 0, 1, 2\}$ is a basis of $\mathbb{F}_{5^3}/\mathbb{F}_5$. Suppose that $\sum_{t=0}^2 \lambda_t(t - \alpha_0)^{-1} = 0$ with $\lambda_t \in \mathbb{F}_5$. Multiplying through by $\prod_{t=0}^2 (t - \alpha_0) \ne 0$ shows that $\alpha_0$ is a root of the polynomial of degree $\le 2$ given by $h(T) := \lambda_0(1 - T)(2 - T) + \lambda_1(-T)(2 - T) + \lambda_2(-T)(1 - T) \in \mathbb{F}_5[T]$. Since $[\mathbb{F}_5(\alpha_0) : \mathbb{F}_5] = 3$, we must have $h(T) \equiv 0$. Substituting $T = 0, 1, 2$ in turn gives $\lambda_0 = \lambda_1 = \lambda_2 = 0$. By linearity, for every $\xi \in \mathbb{F}_{5^3}$ we therefore have $\mathrm{Tr}_{\mathbb{F}_{5^3}/\mathbb{F}_5}(\eta\xi) = 0$. Since $\mathbb{F}_{5^3}/\mathbb{F}_5$ is a finite separable extension, its bilinear trace pairing $(x, y) \mapsto \mathrm{Tr}_{\mathbb{F}_{5^3}/\mathbb{F}_5}(xy)$ is nondegenerate. (Indeed, if $\eta \ne 0$, then $\eta\xi$ would range over $\mathbb{F}_{5^3}$, so the polynomial of degree $25$ given by $T^{25} + T^5 + T$ would have, in $\mathbb{F}_{5^3}$, a total of $125$ roots, a contradiction.) Hence $\eta = 0$, i.e., $\alpha = \beta = \gamma = 0$, and $\Psi$ is bijective. $\square$

\Subheading{Lemma 3.5 (The nonsingularity principle for isotropic subspaces and the correspondence of nonsingular zeros under quartic elimination)}

\entry{1.5}{1.}{\textbf{Nonsingularity principle for isotropic subspaces.} Let $(f, g)$ be a mixed system on $\mathbb{F}_5^m$, and let $W \subset \mathbb{F}_5^m$ be a linear subspace such that $g|_W \equiv 0$ as a polynomial identity. If $e \in W \setminus \operatorname{Sing}(g)$ is a nonsingular zero of $f|_W$, then $e$ is a nonsingular zero of $(f, g)$ with Jacobian of rank $2$.}
\entry{1.5}{2.}{\textbf{Correspondence of nonsingular zeros under quartic elimination.} Suppose that $g(x_1, x_2, y) = x_1 x_2 + g_2(y)$ and $f(x_1, x_2, y) = \lambda x_1 g_2(y) + f_3(x_2, y)$ with $\lambda \in \mathbb{F}_5^\times$, and put $H(x_2, y) := x_2 f_3(x_2, y) - \lambda g_2(y)^2$. If $y^* \in \mathbb{F}_5^{m-2}$ satisfies $H(1, y^*) = 0$ and $\nabla_y H(1, y^*) \ne 0$, then, on setting $x_1^* := -g_2(y^*)$, we obtain a point $x^* = (x_1^*, 1, y^*)$ that is a nonsingular zero of $(f, g)$ with Jacobian of rank $2$.}

\textbf{Proof.}\quad{}1. Since $e \notin \operatorname{Sing}(g)$, we have $\nabla g(e) \ne 0$. For any $w \in W$, the identity $g(e + tw) = t(w \cdot \nabla g(e)) + t^2 g(w) \equiv 0$ implies $\nabla g(e)|_W \equiv 0$. On the other hand, $\nabla f(e)|_W = \nabla(f|_W)(e) \ne 0$, so $\nabla f(e)$ and $\nabla g(e)$ are linearly independent.

\entry{1.5}{2.}{Direct substitution gives $g(x^*) = x_1^* + g_2(y^*) = 0$ and $f(x^*) = \lambda x_1^* g_2(y^*) + f_3(1, y^*) = H(1, y^*) = 0$. Moreover, $\nabla g(x^*) = (1,\ x_1^*,\ \nabla_y g_2(y^*))$ and $\nabla f(x^*) = (\lambda g_2(y^*),\ \partial_{x_2}f_3(1, y^*),\ \lambda x_1^*\nabla_y g_2(y^*) + \nabla_y f_3(1, y^*))$. Suppose for a contradiction that these two gradients are linearly dependent. Comparing their first components gives $\nabla f(x^*) = \lambda g_2(y^*)\nabla g(x^*)$. Comparing the $y$-components and substituting $x_1^* = -g_2(y^*)$ gives}
\[
\nabla_y H(1, y^*) = \nabla_y f_3(1, y^*) - 2\lambda g_2(y^*)\nabla_y g_2(y^*) = 0,
\]
contrary to the hypothesis. $\square$

\Subheading{Lemma 3.6 (The isotropic line lemma over $\mathbb{F}_5$ and the sum-of-squares obstruction on $\mathbb{F}_5^2$)}

\entry{1.5}{1.}{\textbf{Table of pointwise admissible pairs and isotropic line lemma.}}
\entry{3.1500000000000004}{\textbullet}{(a) \textbf{Table of pointwise admissible pairs.} For any fixed pair of constants $(B, C) \in \mathbb{F}_5^2$, the univariate cubic $p(w) := w^3 + Bw + C$ has no simple root in $\mathbb{F}_5$ if and only if $(B, C)$ falls into one of the following cases. Either the pair is $(0, 0)$, or $B \in \{1, 2\}$ and $C^2 = 1$, or $B \in \{3, 4\}$ and $C^2 = 4$. In particular, $B = 0 \iff C = 0$.}
\entry{3.1500000000000004}{\textbullet}{(b) Let $B(t), C(t) \in \mathbb{F}_5[t]$ satisfy $\deg B \le 2$ and $\deg C \le 3$. Suppose that for every $t \in \mathbb{F}_5$ the polynomial $p_t(w) := w^3 + B(t)w + C(t)$ has no simple root in $\mathbb{F}_5$, and that whenever $B(t_0) = 0$ we have $C'(t_0) = 0$. Then $B(t)$ has no simple root in $\mathbb{F}_5$.}
\entry{3.1500000000000004}{\textbullet}{(c) Under the hypotheses of (b), if $B(t)$ is constant, then $C(t)$ is also constant.}
\entry{1.5}{2.}{\textbf{Sum-of-squares obstruction on $\mathbb{F}_5^2$.} Let $\lambda'', c_0 \in \mathbb{F}_5^\times$, let $\nu \in \{2, 3\}$ be a nonsquare modulo $5$, and let $\tilde{R}(x, y) \in \mathbb{F}_5[x, y]$ be a polynomial of total degree $\le 3$. Then the polynomial $P(x, y) := -\lambda''(x^2 - \nu y^2)^2 + \tilde{R}(x, y)$ cannot have the property that for every $(x, y) \in \mathbb{F}_5^2$ we have $P(x, y)^2 = c_0^2$.}

\textbf{Proof.}\quad{}1. (a) We determine when $p(w) = w^3 + Bw + C$ has no simple root in $\mathbb{F}_5$ by classifying all such pairs $(B, C) \in \mathbb{F}_5^2$.
\entry{1.5}{\textbullet}{If $p(w)$ has a root in $\mathbb{F}_5$, say $r$, but no simple root, it factors as $(w - r)^2(w - s)$. Comparing the coefficients of $w^2$ gives $2r + s = 0$, i.e., $s = -2r$. If $r \ne 0$, then $\operatorname{char}(\mathbb{F}_5) = 5 \ne 3$ implies $s - r = -3r \ne 0$, so $s$ is a simple root, a contradiction. Thus the only admissible case with a root is $r = s = 0$, i.e., $(B, C) = (0, 0)$.}
\entry{1.5}{\textbullet}{Suppose that $p(w)$ has no root in $\mathbb{F}_5$. First consider $B = 0$. Since $\gcd(3, 5 - 1) = 1$, the cubing map $w \mapsto w^3$ is a permutation (bijection) of $\mathbb{F}_5$. Thus for every $C \in \mathbb{F}_5$ the equation $w^3 + C = 0$ has a root, ruling out the case $B = 0$. For $B \in \mathbb{F}_5^\times$ we tabulate the values of $w \mapsto w^3 + Bw$ at $w = 0, 1, 2, 3, 4$ modulo $5$.}
\entry{2.6}{\textbullet}{For $B = 1$ the successive values are $(0, 2, 0, 0, 3)$, omitting $\{1, 4\}$. Thus there is no root $\iff -C \in \{1, 4\} \iff C^2 = 1$.}
\entry{2.6}{\textbullet}{For $B = 2$ the successive values are $(0, 3, 2, 3, 2)$, omitting $\{1, 4\}$. Thus there is no root $\iff C^2 = 1$.}
\entry{2.6}{\textbullet}{For $B = 3$ the successive values are $(0, 4, 4, 1, 1)$, omitting $\{2, 3\}$. Thus there is no root $\iff C^2 = 4$.}
\entry{2.6}{\textbullet}{For $B = 4$ the successive values are $(0, 0, 1, 4, 0)$, omitting $\{2, 3\}$. Thus there is no root $\iff C^2 = 4$.}
\follow{1.1}{This completes the table of admissible pairs. The converse follows immediately from the repeated-root factorization and the table of values above.}

(b) Suppose for a contradiction that $B(t)$ has a simple root $t_0 \in \mathbb{F}_5$. By translation we may assume that $t_0 = 0$. The table of admissible pairs and the hypotheses give $B(0) = C(0) = C'(0) = 0$, so we may write $C(t) = t^2(c_3 t + c_2)$ with $c_2, c_3 \in \mathbb{F}_5$.
\entry{1.5}{\textbullet}{If $\deg B = 1$, then $B(t) = b_1 t$ with $b_1 \in \mathbb{F}_5^\times$, and this polynomial is nonzero everywhere on $\mathbb{F}_5^\times$. By the table of admissible pairs, $C(t)$ is also nonzero everywhere on $\mathbb{F}_5^\times$, so $c_3 t + c_2$ has no zero in $\mathbb{F}_5^\times$. If $c_2, c_3$ were both nonzero, then $t = -c_2 c_3^{-1} \in \mathbb{F}_5^\times$ would be a zero, a contradiction. Thus $c_2 c_3 = 0$ and $(c_2, c_3) \ne (0, 0)$. In the case $c_3 = 0, c_2 \ne 0$, the function $C(t) = c_2 t^2$ is even, and in the case $c_2 = 0, c_3 \ne 0$, the function $C(t) = c_3 t^3$ is odd. In both cases $C(1)^2 = C(-1)^2$. On the other hand, $B(1) = b_1$ and $B(-1) = -b_1$ are negatives of each other, and negation maps $\{1, 2\}$ bijectively onto $\{3, 4\}$. Hence one of $B(1)$ and $B(-1)$ lies in $\{1, 2\}$ and the other in $\{3, 4\}$. By the table, one of $C(1)^2$ and $C(-1)^2$ must be $1$ and the other $4$, contradicting $C(1)^2 = C(-1)^2$.}
\entry{1.5}{\textbullet}{If $\deg B = 2$, then $B(t) = b_2 t(t - r)$ with $b_2, r \in \mathbb{F}_5^\times$. At $t = r$ we likewise have $C(r) = C'(r) = 0$, so $t^2(t - r)^2 \mid C(t)$. Since $\deg C \le 3$, it follows that $C \equiv 0$. The table then implies that $B(t)$ vanishes everywhere on $\mathbb{F}_5$, contradicting $\deg B = 2 < 5$.}

(c) Suppose that $B(t) \equiv B_0$ is constant. If $B_0 = 0$, then $C(t)$ vanishes everywhere on $\mathbb{F}_5$, and since $\deg C \le 3 < 5$ we obtain $C \equiv 0$. If $B_0 \ne 0$, the table shows that $C(\mathbb{F}_5)$ is contained in a two-element set $\{\pm c_0\}$. However, if $\deg C = 1$, then $C$ takes all $5$ values. If $\deg C = 2$, completing the square gives $a(t - r)^2 + b$ with $a \ne 0$, which takes the three distinct values $b, b + a, b + 4a$. If $\deg C = 3$, Lemma 3.1(2) shows that $C$ restricted to $\mathbb{F}_5$ takes at least $3$ distinct values. Hence $\deg C \le 0$, i.e., $C(t)$ is constant.

\entry{1.5}{2.}{Suppose for a contradiction that for every $(x, y) \in \mathbb{F}_5^2$ we have $P(x, y)^2 = c_0^2$. Summing gives}
\[
\sum_{x, y \in \mathbb{F}_5} P(x, y)^2 = 25 c_0^2 \equiv 0 \pmod 5.
\]
On the other hand, in $\mathbb{F}_5$, for exponents $0 \le e \le 8$ the power sum $\sum_{x \in \mathbb{F}_5} x^e$ (with the convention $0^0 = 1$) is nonzero only when $e \in \{4, 8\}$, in which case its value modulo $5$ is $4 \equiv -1 \pmod 5$. For all other $e \in \{0, 1, 2, 3, 5, 6, 7\}$ it is congruent to $0 \pmod 5$. Hence whenever $i + j \le 8$ for a pair of nonnegative integers $(i, j)$, the sum of products $\sum_{x, y \in \mathbb{F}_5} x^i y^j = (\sum_x x^i)(\sum_y y^j)$ is nonzero modulo $5$ \textbf{if and only if} $(i, j) = (4, 4)$, in which case it equals $(-1)(-1) = 1 \pmod 5$. Expanding gives
\[
P(x, y)^2 = (\lambda'')^2(x^2 - \nu y^2)^4 - 2\lambda''(x^2 - \nu y^2)^2 \tilde{R}(x, y) + \tilde{R}(x, y)^2.
\]
The last two terms both have total degree $\le 7 < 8$ and thus contribute nothing to the $x^4 y^4$ term. In the first term the coefficient of $x^4 y^4$ is $\binom{4}{2}(\lambda'')^2 (-\nu)^2 = 6(\lambda'')^2\nu^2 \equiv (\lambda'')^2\nu^2 \pmod 5$. Hence
\[
\sum_{x, y \in \mathbb{F}_5} P(x, y)^2 \equiv (\lambda'')^2 \nu^2 \not\equiv 0 \pmod 5,
\]
a contradiction. $\square$

\Needspace{6\baselineskip}
\Heading{4. Existence of a nonsingular zero of the reduced system over the field of five elements}

\Needspace{4\baselineskip}\textbf{Theorem 4.1.}\quad{}Let $(f, g) \in \mathbb{F}_5[x_1, \dots, x_{14}]^2$ be a mixed system in fourteen variables, with $f$ cubic and $g$ quadratic. Suppose it satisfies the three height conditions (2.10)
\[
h(g) \ge 3,\qquad h(f - lg) \ge 4\ \ \big(\forall l \in (\mathbb{F}_5^{14})^*\big),\qquad h(f, g) \ge 6.
\]
Then $(f, g)$ has a nonzero nonsingular zero in $\mathbb{F}_5^{14}$ at which the Jacobian has rank $2$.

\textbf{Proof.}\quad{}By the definition of equivalence of systems, choose a representative attaining the minimum order $m := o(f, g)$, say $(f_*, g_*) = ((f - l_* g) \circ \bar{\tau}_*,\ g \circ \bar{\tau}_*)$, so that only the variables $x_1, \dots, x_m$ occur. The restriction of $(f_*, g_*)$ to $\mathbb{F}_5^m$ satisfies the same three lower bounds on the heights. Indeed, extending a subspace of $\mathbb{F}_5^m$ of codimension $d$ by allowing the last $14 - m$ coordinates to vary freely gives a subspace of $\mathbb{F}_5^{14}$ of codimension $d$. Moreover, extending any $l \in (\mathbb{F}_5^m)^*$ by zero to $\tilde{l} \in (\mathbb{F}_5^{14})^*$ gives $f_* - \tilde{l}g_* = (f - (l_* + \tilde{l}\circ\bar{\tau}_*^{-1})g) \circ \bar{\tau}_*$. If $\bar{u} \in \mathbb{F}_5^m \setminus \{0\}$ is a nonsingular zero of $(f_*, g_*)$ of rank $2$, then $\bar{x} := \bar{\tau}_*(\bar{u}, 0) \in \mathbb{F}_5^{14} \setminus \{0\}$ is a common zero of $(f, g)$. Its Jacobian is obtained from that of $(f_*, g_*)$ at $(\bar{u}, 0)$ by multiplication on the left by $\begin{pmatrix} 1 & l_*(\bar{x}) \\ 0 & 1 \end{pmatrix}$ and on the right by $\bar{\tau}_*^{-1}$. Both factors are invertible, so the rank remains $2$. We henceforth denote $(f_*, g_*)$ by $(f, g)$ and work over $\mathbb{F}_5^m$.

Since $h(f, g) \ge 6$, we have $m \ge 6$. If $m = 6$, Warning's theorem ($6 > 3 + 2$) gives a nonzero common zero $e_1$. Taking a basis containing $e_1$ and setting the remaining $5$ coordinates equal to zero gives $h(f, g) \le 5$, a contradiction. Thus $m \ge 7$.

Suppose, to the contrary, that $(f, g)$ has no nonsingular zero in $\mathbb{F}_5^m$ of rank $2$. Since $\operatorname{char}(\mathbb{F}_5) = 5 \ne 2$, write $r := \operatorname{rank}(g) = o(g)$, $V_0 := \operatorname{Sing}(g) = \ker(M_g) \subset \mathbb{F}_5^m$, and $a := \dim V_0 = m - r$. We first use $h(g) \ge 3$ to determine the possible values of $r$.
\entry{1.5}{\textbullet}{If $r \le 2$, the form $g$ involves only $r$ variables, and setting them all equal to zero gives $h(g) \le 2$.}
\entry{1.5}{\textbullet}{If $r = 3$, Warning's theorem implies that $g$ is isotropic, hence isometric to $z_1 z_2 + c z_3^2$. Setting $z_1 = z_3 = 0$ gives $h(g) \le 2$.}
\entry{1.5}{\textbullet}{If $r = 4$, the same argument gives an orthogonal decomposition $z_1 z_2 \perp q_2(z_3, z_4)$. If $q_2$ is isotropic, then $g \cong z_1 z_2 + z_3 z_4$, and setting $z_1 = z_3 = 0$ gives $h(g) \le 2$. If $q_2$ is anisotropic, choose an orthogonal basis in which $q_2(z_3,z_4) = \rho_3 z_3^2 + \rho_4 z_4^2$ with $\rho_3,\rho_4 \in \mathbb{F}_5^\times$. Then $\rho_3 z_3^2$ and $1 - \rho_4 z_4^2$ each take exactly $3$ values in $\mathbb{F}_5$. Since $3 + 3 > 5$, the pigeonhole principle shows that $q_2$ represents $1$. Thus $q_2 \cong z_3^2 - \nu z_4^2$ with $\nu \in \{2, 3\}$. Since $3 \equiv 2 \cdot 2^2 \pmod 5$, rescaling $z_4$ gives an \textbf{isometry} with $z_3^2 - 2 z_4^2$. The resulting quaternary quadratic form is elliptic and satisfies $h(g) = 3$.}

Thus only two cases remain, namely $r = 4$ (elliptic type) and $r \ge 5$.

\Subheading{4.1 Case 1. $r = 4$ (elliptic type)}

Choose a basis realizing the isometry $g(z) = z_1 z_2 + z_3^2 - 2 z_4^2$. Write $V_0 = \operatorname{Sing}(g) = \{z = 0\}$, of dimension $a = m - 4 \ge 7 - 4 = 3$, and put $f_0 := f|_{V_0}$. For each $P \in Q_2^-(\mathbb{F}_5)$ (that is, $g(P) = 0, P \ne 0$), set $W_P := V_0 \oplus \mathbb{F}_5 P$. Then $\dim W_P = a + 1 \ge 4$, $\operatorname{codim}_{\mathbb{F}_5^m}(W_P) = 3$, and $g|_{W_P} \equiv 0$ as a polynomial. By (2.9),
\[
h(f|_{W_P}) \ge h(f, g) - 3 \ge 3.
\]

\entry{1.5}{\textbullet}{Suppose that some $P \in Q_2^-(\mathbb{F}_5)$ satisfies $o(f|_{W_P}) \ge 4$. Applying Lemma 3.2 to $f|_{W_P}$ and the hyperplane $V_0 \subset W_P$ gives a nonsingular zero of $f|_{W_P}$ in $W_P \setminus V_0$, say $e$. By Lemma 3.5(1), $e$ is a nonsingular zero of $(f, g)$ of rank $2$, a contradiction.}
\entry{1.5}{\textbullet}{Thus for \textbf{every} $P \in Q_2^-(\mathbb{F}_5)$ we have $o(f|_{W_P}) \le 3$. Together with $h(f|_{W_P}) \ge 3$ and $h \le o$, this forces $o(f|_{W_P}) = h(f|_{W_P}) = 3$. Write $R_P := R(f|_{W_P}) \subset W_P$, so that $\dim R_P = (a + 1) - 3 = a - 2$. Then $f|_{W_P}$ induces a ternary cubic form on the $3$-dimensional quotient $W_P / R_P$. If the quotient form had a nontrivial zero $\bar{v}$, the inverse image of the line $\mathbb{F}_5 \bar{v}$ in $W_P$ would be the subspace $R_P \oplus \mathbb{F}_5 v$ of codimension $2$. On this subspace $f|_{W_P}$ would vanish identically as a polynomial, contradicting $h(f|_{W_P}) = 3$. The three-dimensional quotient form is therefore anisotropic, so the zero set of $f|_{W_P}$ in $W_P$ is precisely the translation kernel $R_P$.}

Put $Z_0 := \{v \in V_0 : f_0(v) = 0\}$. Then for every $P \in Q_2^-(\mathbb{F}_5)$ we have
\[
Z_0 = \{v \in W_P : f|_{W_P}(v) = 0\} \cap V_0 = R_P \cap V_0.
\]
In particular, $Z_0$ is a linear subspace of $V_0$, and $Z_0 \subset R_P$ for every $P \in Q_2^-(\mathbb{F}_5)$. The inclusions $V_0 \subset R_P + V_0 \subset W_P$ imply $\dim(R_P + V_0) \in \{a, a + 1\}$. The dimension formula therefore gives the codimension of $Z_0$ in $V_0$ as
\[
s := a - \dim Z_0 = \dim(R_P + V_0) - (a - 2) \in \{2, 3\}.
\]
Choose a direct sum decomposition $V_0 = V_1 \oplus Z_0$, where $\dim V_1 = s$ with coordinates $y = (y_1, \dots, y_s)$, and $Z_0$ has dimension $b := a - s$ with coordinates $w = (w_1, \dots, w_b)$. Put $\tilde{f}_0(y) := f_0(y, 0)$. Then $\tilde{f}_0$ is an anisotropic cubic form in $s$ variables.

Since $Z_0 \subset R_P$ for all $P \in Q_2^-(\mathbb{F}_5)$, the polynomial $\Delta(y, w, z) := f(y, w, z) - f(y, 0, z)$ satisfies, for every $P \in Q_2^-(\mathbb{F}_5)$, the identity $\Delta(y, w, tP) \equiv 0$ as a polynomial in $y, w, t$. Decompose $\Delta(y, w, z)$ into its homogeneous parts in $z$ of degrees $0, 1, 2$. There is no $z^3$ term, since setting $w = 0$ gives $\Delta \equiv 0$.
\entry{1.5}{\textbullet}{In $z$, the part of degree $0$ is $f_0(y, w) - f_0(y, 0) \equiv 0$.}
\entry{1.5}{\textbullet}{In $z$, the part of degree $1$ is $\sum y_i w_j L_{ij}(z) + \sum_{j \le l} w_j w_l L'_{jl}(z)$, and each linear form $L_{ij}, L'_{jl}$ vanishes on $Q_2^-(\mathbb{F}_5)$. The four explicit vectors $(1, 0, 0, 0), (0, 1, 0, 0), (-1, 1, 1, 0), (2, 1, 0, 1) \in Q_2^-(\mathbb{F}_5)$ are the rows of a lower triangular matrix of full rank and hence span $\mathbb{F}_5^4$. Thus the part in $z$ of degree $1$ vanishes identically.}
\entry{1.5}{\textbullet}{In $z$, the part of degree $2$ is $\sum_{j=1}^b w_j q_j(z)$, and each quadratic form $q_j(z)$ vanishes on $Q_2^-(\mathbb{F}_5)$. By Lemma 3.3(1), there exists $\mu_j \in \mathbb{F}_5$ such that $q_j(z) = \mu_j g(z)$.}

Thus the cubic form $f^*(y, z) := f(y, w, z) - \left(\sum_{j=1}^b \mu_j w_j\right) g(z)$ in the equivalent system is independent of $w$. We consider the two cases $s = 2, 3$.
\entry{1.5}{\textbullet}{\textbf{Suppose $s = 2$.} The system $(f^*(y_1, y_2, z), g(z))$ involves only $2 + 4 = 6$ variables. By Warning's theorem ($6 > 3 + 2$), it has a nonzero common zero $e^* \in \mathbb{F}_5^6$. Extend $e^*$ to a basis of $\mathbb{F}_5^6$ and set the remaining $5$ coordinates equal to zero, leaving all $w$ free. This gives a subspace of $\mathbb{F}_5^m$ of codimension $5$ on which $f^*, g$ both vanish identically. Thus $h(f, g) = h(f^*, g) \le 5 < 6$, a contradiction.}
\entry{1.5}{\textbullet}{\textbf{Suppose $s = 3$.} Then $\tilde{f}_0(y_1, y_2, y_3)$ is an anisotropic ternary cubic form. For each $P \in Q_2^-(\mathbb{F}_5)$, the form $f^*(y, tP)$ on the $4$-dimensional space $V_1 \oplus \mathbb{F}_5 P$ has $o = 3$. Its $1$-dimensional kernel of redundant directions cannot lie in $V_1$, since $\tilde{f}_0$ is anisotropic and hence $R(\tilde{f}_0) = \{0\}$. The kernel is therefore spanned by a unique vector of the form $(v_P, P)$ with $v_P \in \mathbb{F}_5^3$. This gives the identity}
\[
f^*(y, tP) \equiv f^*(y - t v_P, 0) = \tilde{f}_0(y - t v_P).
\]
\follow{1.1}{Write $f^*(y, z) = \tilde{f}_0(y) + \sum_{k=1}^4 z_k B_k(y) + \sum_{i=1}^3 y_i \tilde{q}_i(z) + c(z)$, where the $B_k$ are quadratic forms in $y$. Comparing coefficients of $t^1$ on both sides of the preceding identity gives $B(P) := \sum_{k=1}^4 P_k B_k(y) = -v_P \cdot \nabla \tilde{f}_0(y)$. Consider the linear map $T : \mathbb{F}_5^3 \to \operatorname{Sym}^2(\mathbb{F}_5^3)$ given by $v \mapsto -v \cdot \nabla \tilde{f}_0(y)$. If $T(v) \equiv 0$ and $v \ne 0$, choose a basis with $v = e_1$. Then $\partial_{y_1}\tilde{f}_0 \equiv 0$. Since $\operatorname{char}(\mathbb{F}_5) = 5 > 3$, this forces $\tilde{f}_0$ to be independent of $y_1$, whence $\tilde{f}_0(e_1) = 0$, contradicting anisotropy. Thus $T$ is injective. Since $Q_2^-(\mathbb{F}_5)$ spans $\mathbb{F}_5^4$ and $B(Q_2^-(\mathbb{F}_5)) \subset T(\mathbb{F}_5^3)$, we have $B(\mathbb{F}_5^4) \subset T(\mathbb{F}_5^3)$. Consequently $A := T^{-1} \circ B : \mathbb{F}_5^4 \to \mathbb{F}_5^3$ is a linear map satisfying $A(P) = v_P$ for all such points ($\forall P \in Q_2^-(\mathbb{F}_5)$). Make the invertible change of variables $y' := y - Az$ and put $f^{**}(y', z) := f^*(y' + Az, z)$. Then for all $P \in Q_2^-(\mathbb{F}_5)$ we have $f^{**}(y', tP) \equiv \tilde{f}_0(y')$. Grouping terms by degree in $z$, write $f^{**}(y', z) = \tilde{f}_0(y') + \sum_{k=1}^4 z_k B'_k(y') + \sum_{i=1}^3 y'_i \hat{q}_i(z) + \hat{c}(z)$. Since $Q_2^-(\mathbb{F}_5)$ spans $\mathbb{F}_5^4$, we have $B'_k \equiv 0$ for each index. Lemma 3.3(1)(2) gives $g \mid \hat{q}_i$ and $g \mid \hat{c}$. Thus there is a linear form $l$ such that $f - lg$ in the new basis equals $\tilde{f}_0(y'_1, y'_2, y'_3)$, giving $h(f - lg) \le 3 < 4$, a contradiction.}

\Subheading{4.2 Case 2 ($r \ge 5$)}

\textbf{Step 1 (Ensuring $\nabla g(e_1) \ne 0$ at some common zero $e_1$)}. If $r \ge 6$, Warning's theorem (since $m = a + r > 5$) gives the lower bound $N(f, g) \ge 5^{a + r - 5} \ge 5^{a+1} > 5^a = |V_0|$ for the number of common zeros, so there must be a zero $e_1 \notin V_0$. If $r = 5$, Warning's theorem gives $N(f, g) \ge 5^a = |V_0|$. If all the zeros lay in $V_0$, then $f$ would vanish at every point of $V_0$. By Lemma 3.1(1b) (since $3 \le 5$), we would have $f|_{V_0} \equiv 0$ as a polynomial identity. Together with $g|_{V_0} \equiv 0$, this would imply $h(f, g) \le \operatorname{codim}(V_0) = 5 < 6$, a contradiction. Thus $(f, g)$ has an $\mathbb{F}_5$-zero $e_1 \notin V_0$, so $\nabla g(e_1) \ne 0$.

\textbf{Step 2 (Normalization, two linear eliminations, and a direct treatment of the case $f_2 \equiv 0$)}. Suppose for a contradiction that $(f, g)$ has no nonsingular zero of rank $2$. Then there exists $\lambda_0 \in \mathbb{F}_5$ such that $\nabla f(e_1) = \lambda_0 \nabla g(e_1)$. Since $2 g(e_1) = e_1 \cdot \nabla g(e_1) = 0$, we can choose a basis of $\mathbb{F}_5^m$ in which $e_1 = (1, 0, \dots, 0)$ and the linear form $x \mapsto x \cdot \nabla g(e_1)$ is the coordinate $x_2$. We then have $g(x) = x_1 x_2 + \mu x_2^2 + x_2 M(x_3, \dots, x_m) + g_2(x_3, \dots, x_m)$. Keeping $e_1$ and $x_2, \dots, x_m$ fixed, we make the invertible change of variables $x_1 \mapsto x_1 - \mu x_2 - M(x_3, \dots, x_m)$ to put $g$ in the form
\[
g(x) = x_1 x_2 + g_2(y),\qquad y := (x_3, \dots, x_m) \in \mathbb{F}_5^k,\quad k := m - 2 \ge 5,
\]
where $r_2 := \operatorname{rank}(g_2) = r - 2 \ge 3$. In these coordinates, since $f(e_1) = 0$ and $\nabla f(e_1) = (0, \lambda_0, 0, \dots, 0)$, we can write
\[
f(x) = \lambda_0 x_1^2 x_2 + x_1\big(x_2 L_0(x_2, y) + \tilde{f}_2(y)\big) + \tilde{f}_3(x_2, y).
\]
We perform two successive linear eliminations, each preserving equivalence of the system. First set $f^{(1)} := f - \lambda_0 x_1 g = x_1(x_2 L_0(x_2, y) + \tilde{f}_2(y) - \lambda_0 g_2(y)) + \tilde{f}_3(x_2, y)$ to eliminate the term $x_1^2 x_2$. Then set $f^{(2)} := f^{(1)} - L_0(x_2, y) g$ to eliminate the term $x_1 x_2 L_0(x_2, y)$. The two operations together amount to $f \mapsto f - (\lambda_0 x_1 + L_0) g$. Relabeling, we obtain the equivalent system
\[
g(x) = x_1 x_2 + g_2(y),\qquad f(x) = x_1 f_2(y) + f_3(x_2, y), \tag{4.1}
\]
which still satisfies the three height bounds $h(g) \ge 3,\ h(f - lg) \ge 4,\ h(f, g) \ge 6$.

\entry{1.5}{\textbullet}{\textbf{Suppose $f_2 \equiv 0$}. Then $f(x) = f_3(x_2, y)$ is independent of $x_1$, and $h(f_3) = h(f) \ge 4$. Since $f_3$ vanishes identically on $R(f_3)$, we immediately obtain $o(f_3) \ge h(f_3) \ge 4$. Applying Lemma 3.2 to $f_3(x_2, y)$ and the linear form $L = x_2$ gives a nonsingular zero $(x_2^*, y^*)$ with $x_2^* \ne 0$ and $\nabla_{(x_2, y)}f_3(x_2^*, y^*) \ne 0$. Set $x_1^* := -(x_2^*)^{-1}g_2(y^*)$. Then $x^* := (x_1^*, x_2^*, y^*)$ satisfies $g(x^*) = 0$ and $f(x^*) = 0$, and the Jacobian matrix}
\[
\binom{\nabla f(x^*)}{\nabla g(x^*)} = \begin{pmatrix} 0 & \nabla_{(x_2, y)}f_3(x_2^*, y^*) \\ x_2^* & (x_1^*,\ \nabla_y g_2(y^*)) \end{pmatrix}
\]
\follow{1.1}{has first column $(0, x_2^*)^T$ with $x_2^* \ne 0$ and a nonzero first row. Hence it has rank $2$, a contradiction.}

\textbf{Step 3 (The case $f_2 \not\equiv 0$ and reduction in dimension via the Jacobian on $x_2 = 0$)}. Assume henceforth that $f_2 \not\equiv 0$. Write $V_0 := \operatorname{Sing}(g_2) \subset \mathbb{F}_5^k$, where $\dim V_0 = a = k - r_2 = m - r$. Split the coordinates as $y = (z, w)$, taking $z \in \mathbb{F}_5^{r_2}$ so that $g_2(z)$ is nondegenerate and taking $w \in V_0$.

We first show that $f_2(z, w) = \lambda g_2(z)$ for some $\lambda \in \mathbb{F}_5^\times$. Take any $y^* = (z^*, w^*)$ satisfying $g_2(z^*) = 0$ and $z^* \ne 0$ (so $\nabla_y g_2(y^*) \ne 0$). If $f_2(y^*) \ne 0$, set $x_1^* := -f_3(0, y^*)/f_2(y^*)$. At the common zero $x^* = (x_1^*, 0, y^*)$, the first column of the Jacobian is $(f_2(y^*), 0)^T$ and the second row contains $\nabla_y g_2(y^*) \ne 0$. Thus the Jacobian has rank $2$, a contradiction. Hence for every nonzero isotropic $z^*$ and every $w \in V_0$ we have $f_2(z^*, w) = 0$. Write $f_2(z, w) = f_{2,0}(z) + \sum_{j=1}^a w_j M_j(z) + q_w(w)$. Fix any nonzero isotropic $z^*$, which exists since $r_2 \ge 3$. The polynomial $w \mapsto f_2(z^*, w)$ has degree $\le 2 < 5$ and vanishes everywhere, so Lemma 3.1(1a) gives $q_w \equiv 0$, $M_j(z^*) = 0$, and $f_{2,0}(z^*) = 0$. Since $r_2 \ge 3$, the nondegenerate quadratic form can be written up to isometry as $z_1 z_2 + \sum_{i=3}^{r_2} c_i z_i^2$ with $c_i \ne 0$. Its isotropic vectors $e_1, e_2$ and $-c_i e_1 + e_2 + e_i$ ($3 \le i \le r_2$) span $\mathbb{F}_5^{r_2}$, so $M_j \equiv 0$ for every index. Lemma 3.3(1) now gives $f_{2,0}(z) = \lambda g_2(z)$, where $\lambda \in \mathbb{F}_5^\times$ since $f_2 \not\equiv 0$.

Set $f'(x) := f(x) - \lambda x_1 g(x) = -\lambda x_1^2 x_2 + f_3(x_2, y)$ and expand $f_3(x_2, y) = f_0(y) + x_2 q_1(y) + x_2^2 l_1(y) + c_3 x_2^3$. Suppose $f_0|_U \equiv g_2|_U \equiv 0$ on a subspace $U \subset \mathbb{F}_5^k$ of $\mathbb{F}_5^k$ of codimension $d$. The subspace $\{x_2 = 0,\ y \in U\} \subset \mathbb{F}_5^m$, with $x_1$ free, has codimension $d + 1$, and both forms $f', g$ vanish identically on it. Thus $d + 1 \ge h(f', g) = h(f, g) \ge 6$, whence
\[
h(f_0, g_2) \ge 5.
\]
Moreover, suppose that $(f_0, g_2)$ has a zero outside $V_0$, say $y^* = (z^*, w^*)$ (so $z^* \ne 0$ and hence $\nabla_y g_2(y^*) \ne 0$). Then for every $x_1 \in \mathbb{F}_5$, the point $x^* = (x_1, 0, y^*)$ is a zero of $(f', g)$, and
\[
\nabla f'(x^*) = \big(0,\ -\lambda x_1^2 + q_1(y^*),\ \nabla_y f_0(y^*)\big),\qquad \nabla g(x^*) = \big(0,\ x_1,\ \nabla_y g_2(y^*)\big).
\]
If $\nabla_y f_0(y^*)$ and $\nabla_y g_2(y^*)$ are linearly independent, taking $x_1 = 0$ gives a nonsingular zero of rank $2$. If $\nabla_y f_0(y^*) = \mu \nabla_y g_2(y^*)$, then $\nabla f'(x^*) - \mu \nabla g(x^*) = (0,\ -\lambda x_1^2 - \mu x_1 + q_1(y^*),\ 0)$. This quadratic polynomial in $x_1$ (with $-\lambda \ne 0$) has, in $\mathbb{F}_5$, at most $2 < 5$ roots. Choosing $x_1$ that is not a root gives a nonsingular zero of rank $2$, again a contradiction. We thus obtain the following two conclusions.
\entry{1.5}{1.}{\textbf{All zeros of $(f_0, g_2)$ over $\mathbb{F}_5$ must lie in $V_0 = \{z = 0\}$}.}
\entry{1.5}{2.}{Set $H(x_2, y) := x_2 f_3(x_2, y) - \lambda g_2(y)^2$. By Lemma 3.5(2), \textbf{$H(1, y)$ has no nonsingular zero in $\mathbb{F}_5^k$}.}

We now consider the four possibilities for $r_2 \ge 3$ and derive a contradiction in each case.

\Needspace{4\baselineskip}\subsubsection*{Subcase 2a, $r_2 \ge 6$ (equivalently, $r \ge 8$)}
For the system in $k = a + r_2 > 5$ variables given by $(f_0, g_2)$, Warning's theorem yields $N(f_0, g_2) \ge 5^{a + r_2 - 5} \ge 5^{a+1} > 5^a = |V_0|$. Thus there must be a zero outside $V_0$, a contradiction.

\Needspace{4\baselineskip}\subsubsection*{Subcase 2b, $r_2 = 3$ (equivalently, $r = 5$)}
Since $a + 3 = k \ge h(f_0, g_2) \ge 5$, we have $a \ge 2$. Up to isometry we can write $g_2(z) = z_1 z_2 + c z_3^2$ with $c \in \mathbb{F}_5^\times$.

Fix the nonzero isotropic vector $P = (1, 0, 0) \in \mathbb{F}_5^3$ (so $g_2(P) = 0$) and put $U_P := V_0 \oplus \mathbb{F}_5 P \subset \mathbb{F}_5^{a+3}$. Since $\operatorname{codim}_{\mathbb{F}_5^{a+3}}(U_P) = 2$ and $g_2|_{U_P} \equiv 0$, (2.9) gives $h(f_0|_{U_P}) \ge h(f_0, g_2) - 2 \ge 3$. Moreover, all zeros of $f_0|_{U_P}$ over $\mathbb{F}_5$ lie in the hyperplane $V_0 \subset U_P$. If $o(f_0|_{U_P}) \ge 4$, Lemma 3.2 would give a zero in $U_P \setminus V_0$, a contradiction. Together with $h(f_0|_{U_P}) \ge 3$ and $h \le o$, this forces $o(f_0|_{U_P}) = h(f_0|_{U_P}) = 3$.

Write $R_P := R(f_0|_{U_P}) \subset U_P$, so that $\dim R_P = (a + 1) - 3 = a - 2$. Then $f_0|_{U_P}$ induces a ternary cubic form on the $3$-dimensional quotient $U_P / R_P$. If this quotient form had a nontrivial zero $\bar{v}$, the line $\mathbb{F}_5 \bar{v}$ it spans would have inverse image in $U_P$ equal to $R_P \oplus \mathbb{F}_5 v$, a subspace of codimension $2$ on which the original form vanishes identically, contradicting $h(f_0|_{U_P}) = 3$. Thus the three-dimensional quotient form is anisotropic, so the zero set of $f_0|_{U_P}$ is precisely its translation kernel $R_P$. Since all zeros lie in $V_0$, we have $R_P \subset V_0$. Choose a complement of $R_P$ in $V_0$, a $2$-dimensional space $V_1$ such that $V_0 = V_1 \oplus R_P$. Denote the coordinates on $V_1$ by $(w_1, w_2)$ and those on $R_P$ by $u$. Since $V_1 \cap R_P = \{0\}$, the restriction $B_3(w_1, w_2) := f_0(0, w_1, w_2, 0)$ has no nontrivial zero on $V_1$. Thus $B_3$ is an irreducible binary cubic form over $\mathbb{F}_5$.

Restrict $H(1, z, w_1, w_2, u)$ to $u = 0$ and write
\[
\widetilde{H}(z, w_1, w_2) := H(1, z, w_1, w_2, 0) = f_0(z, w_1, w_2, 0) + q_1(z, w_1, w_2, 0) + l_1(z, w_1, w_2, 0) + c_3 - \lambda g_2(z)^2.
\]
Clearly $\widetilde{H}$ has no nonsingular zero in $\mathbb{F}_5^3 \times \mathbb{F}_5^2$. For each fixed $z \in \mathbb{F}_5^3$, consider the polynomial $P_z(w_1, w_2) := \widetilde{H}(z, w_1, w_2)$.
\entry{1.5}{1.}{The leading homogeneous cubic part of $P_z$ in $(w_1, w_2)$ is always $f_0(0, w_1, w_2, 0) = B_3(w_1, w_2)$. Moreover, $P_z$ has no nonsingular zero in $\mathbb{F}_5^2$, since such a zero would give a nonsingular zero of $\widetilde{H}$.}
\entry{1.5}{2.}{The homogeneous quadratic part of $P_z$ in $(w_1, w_2)$, denoted by $Q_{2, z}(w_1, w_2)$, comes only from the terms of $f_0(z, w_1, w_2, 0)$ that are linear in $z$ and from $q_1(0, w_1, w_2, 0)$. It therefore has the affine linear form}
\[
Q_{2, z} = Q^{(0)} + \sum_{i=1}^3 z_i Q^{(i)} \in V_2.
\]

Retain the fixed ternary norm form $\Phi$ and the linear isomorphism $\Psi : \mathbb{F}_5^3 \xrightarrow{\sim} V_2$ of Lemma 3.4. By that lemma, for each $z \in \mathbb{F}_5^3$ there is a unique triple $(\alpha(z), \beta(z), \gamma(z)) \in \mathbb{F}_5^3$ such that $P_z(w_1, w_2) \equiv \Phi(w_1 - \alpha(z), w_2 - \beta(z), \gamma(z))$, whether or not the conjugate lines are concurrent. Applying the inverse isomorphism $\Psi^{-1}$ gives
\[
\big(\alpha(z), \beta(z), \gamma(z)\big) = \Psi^{-1}(Q^{(0)}) + \sum_{i=1}^3 z_i \Psi^{-1}(Q^{(i)}),
\]
so $\alpha(z), \beta(z), \gamma(z) \in \mathbb{F}_5[z_1, z_2, z_3]$ are all affine linear polynomials of total degree $\le 1$. Setting $w_1 = w_2 = 0$ gives, for every $z \in \mathbb{F}_5^3$,
\[
-\lambda g_2(z)^2 + R(z) - \Phi\big(-\alpha(z), -\beta(z), \gamma(z)\big) = 0,
\]
where $R(z) := f_0(z, 0, 0, 0) + q_1(z, 0, 0, 0) + l_1(z, 0, 0, 0) + c_3$ and $\Phi(-\alpha(z), -\beta(z), \gamma(z))$ are both polynomials in $z$ of total degree $\le 3$. The polynomial on the left has total degree $\le 4 < 5$ (hence degree $< 5$ in each variable) and vanishes everywhere on $\mathbb{F}_5^3$. By Lemma 3.1(1a), it is identically zero as a polynomial. Taking its leading homogeneous part of degree four gives $-\lambda g_2(z)^2 \equiv 0$, contradicting $\lambda \ne 0$ and $g_2 \not\equiv 0$.

\Needspace{4\baselineskip}\subsubsection*{A unified treatment of Subcase 2c ($r_2 = 4$) and Subcase 2d ($r_2 = 5$)}
In both subcases we first reduce the problem to one involving a polynomial that is cubic in $w_1$ and has total degree four in $(z, w_1)$. We write $h(z, w_1)$ for this affine polynomial in a small number of variables.
\entry{1.5}{\textbullet}{\textbf{Subcase 2c ($r_2 = 4$, both hyperbolic and elliptic types)}. If $f_0|_{V_0} \equiv 0$, setting $z_1 = z_2 = z_3 = z_4 = 0$ would make both $f_0$ and $g_2$ vanish identically, giving $h(f_0, g_2) \le 4 < 5$, a contradiction. Thus $f_0|_{V_0} \not\equiv 0$, and by Lemma 3.1(1b) we can choose $v \in V_0$ such that $c := f_0(0, v) \ne 0$. Set $h(z, w_1) := H(1, z, w_1 v)$ and $q_*(z) := g_2(z)$, a nondegenerate quadratic form in dimension $d := 4$.}
\entry{1.5}{\textbullet}{\textbf{Subcase 2d ($r_2 = 5$)}. Set $w = 0$. Since all zeros of $(f_0, g_2)$ lie in $V_0$, the form $f_0(z, 0)$ has no nontrivial zero on $\{z \in \mathbb{F}_5^5 : g_2(z) = 0\}$. Since $r_2 = 5 \ge 3$, we can choose a nonzero isotropic vector $v \in \mathbb{F}_5^5$ (so $g_2(v) = 0$). Then $c := f_0(v, 0) \ne 0$. Choose a hyperbolic partner $v' \in \mathbb{F}_5^5$ satisfying $g_2(v') = 0$ and $2 M_{g_2}(v, v') = 1$, and put $U := \operatorname{span}(v, v')^\perp$. Then $\dim U = 3$, the tangent hyperplane is $v^\perp = \mathbb{F}_5 v \oplus U$, and $q_*(z') := g_2|_U(z')$ is a nondegenerate quadratic form in dimension $d := 3$ satisfying $g_2(w_1 v + z') = q_*(z')$. Set $h(z', w_1) := H(1, w_1 v + z', 0)$, again denoting $z'$ by $z \in \mathbb{F}_5^d$.}

In either case we obtain a polynomial with no nonsingular zero in $\mathbb{F}_5^d \times \mathbb{F}_5$ ($d \in \{3, 4\}$), of the form
\[
h(z, w_1) = c w_1^3 + A(z) w_1^2 + B(z) w_1 + C(z),
\]
where $c \in \mathbb{F}_5^\times$, $\deg A \le 1$, $\deg B \le 2$, and $C(z) = -\lambda q_*(z)^2 + R_0(z)$ with $\deg R_0 \le 3$. Divide through by $c$ and apply the invertible polynomial shear $w_1 = \tilde{w}_1 - \frac{1}{3c}A(z)$. This is possible since $\operatorname{char}(\mathbb{F}_5) = 5 \ne 3$ and preserves nonsingularity of zeros. The terms $AB$ and $A^3$ have degree $\le 3$, so the shear leaves the leading quartic part unchanged. The resulting normal form has no nonsingular zero and is given by
\[
\tilde{h}(z, \tilde{w}_1) = \tilde{w}_1^3 + \tilde{B}(z)\tilde{w}_1 + \tilde{C}(z),\qquad \deg \tilde{B} \le 2,\quad \tilde{C}(z) = -\lambda' q_*(z)^2 + R(z),
\]
where $\lambda' := c^{-1}\lambda \in \mathbb{F}_5^\times$ and $\deg R \le 3$.

For each $z \in \mathbb{F}_5^d$, the univariate polynomial $\tilde{w}_1 \mapsto \tilde{h}(z, \tilde{w}_1)$ has no simple root in $\mathbb{F}_5$, since otherwise $\partial_{\tilde{w}_1}\tilde{h} \ne 0$ would give a nonsingular zero. In particular, we can apply the table of admissible values in Lemma 3.6(1a) pointwise, regardless of the total degree of the multivariate polynomial $\tilde{C}$. Whenever $\tilde{B}(z^*) = 0$, we must have $\tilde{C}(z^*) = 0$. Thus $(z^*, 0)$ is a zero of $\tilde{h}$, and the absence of nonsingular zeros forces $\nabla_z \tilde{C}(z^*) = 0$. For $q_*$, consider any isotropic line $z_0 + tu$ with nonzero direction vector satisfying $q_*(u) = 0$. The polynomial $q_*(z_0 + tu) = q_*(z_0) + 2t M_{q_*}(z_0, u)$ has degree at most one in $t$. Hence $t \mapsto \tilde{C}(z_0 + tu)$ has degree $\le 3$, and whenever $\tilde{B}(z_0 + t_0 u) = 0$ we have $\frac{d}{dt}\tilde{C}(z_0 + tu)|_{t = t_0} = u \cdot \nabla_z\tilde{C}(z_0 + t_0 u) = 0$. Lemma 3.6(1b) therefore shows that for every $z_0$ and every isotropic $u$, the polynomial $t \mapsto \tilde{B}(z_0 + tu)$ has no simple root in $\mathbb{F}_5$. Since $d \ge 3$, the isotropic vectors of the nondegenerate quadratic form $q_*$ span $\mathbb{F}_5^d$. Thus if $\tilde{B}(z^*) = 0$, then for every isotropic $u$ we have $u \cdot \nabla \tilde{B}(z^*) = 0$, whence $\nabla \tilde{B}(z^*) = 0$. Consequently, \textbf{every zero of $\tilde{B}(z)$ over $\mathbb{F}_5$ is singular}.

Since $\operatorname{char}(\mathbb{F}_5) = 5 \ne 2$, we can diagonalize the homogeneous quadratic part of $\tilde{B}$ and complete the square. This gives an invertible linear change of coordinates to $(u_1, \dots, u_d)$, affine linear coordinates $y'_i = u_i - \alpha_i$ ($1 \le i \le s$, $s := \operatorname{rank}(\tilde{B}_2)$), a linear form $L(u_{s+1}, \dots, u_d)$, and a constant $\tilde{c} \in \mathbb{F}_5$ such that
\[
\tilde{B} = \sum_{i=1}^s a_i (y'_i)^2 + L(u_{s+1}, \dots, u_d) + \tilde{c}\qquad (a_i \in \mathbb{F}_5^\times).
\]
We rule out all cases that admit a nonsingular zero. If $L \not\equiv 0$, setting $y'_1 = \dots = y'_s = 0$ and solving the linear equation $L = -\tilde{c}$ gives a nonsingular zero. Thus $L \equiv 0$. Now every zero satisfying $(y'_1, \dots, y'_s) \ne 0$ is nonsingular. If $s \ge 3$ and $\tilde{c} = 0$, Warning's theorem shows that $\sum a_i (y'_i)^2$ is isotropic, giving such a zero. If $s \ge 2$ and $\tilde{c} \ne 0$, the expressions $a_1(y'_1)^2$ and $-\tilde{c} - a_2(y'_2)^2$ have value sets in $\mathbb{F}_5$ of cardinality $3$ each. Their value sets intersect by the pigeonhole principle, and necessarily $(y'_1, y'_2) \ne (0, 0)$, again giving a nonsingular zero. We likewise obtain a nonsingular zero if $s = 2, \tilde{c} = 0$ and $a_1(y'_1)^2 + a_2(y'_2)^2$ is hyperbolic, or if $s = 1$ and $-\tilde{c}/a_1 \in \{1, 4\}$. Only four possibilities remain.
\entry{1.5}{1.}{If $s = 0$, then $\tilde{B} \equiv \tilde{c}$.}
\entry{1.5}{2.}{If $s = 1, \tilde{c} = 0$, then $\tilde{B} = a_1 (y'_1)^2$.}
\entry{1.5}{3.}{If $s = 1, -\tilde{c}/a_1 \in \{2, 3\}$, then $\tilde{B} = a_1(y'_1)^2 + \tilde{c}$, which is nowhere zero on $\mathbb{F}_5^d$.}
\entry{1.5}{4.}{We have $s = 2, \tilde{c} = 0$ and $a_1(y'_1)^2 + a_2(y'_2)^2$ is elliptic (anisotropic).}

Write $K_0 := \ker(u_1, \dots, u_s) \subset \mathbb{F}_5^d$ for the common kernel of the linear coordinates, so $\dim K_0 = d - s$. Fix a point $z_0 \in \mathbb{F}_5^d$ satisfying $y'_1(z_0) = \dots = y'_s(z_0) = 0$. On the affine subspace $z_0 + K_0$ we then have the constant value $\tilde{B} \equiv \tilde{c}$.

\textbf{Key claim}. \emph{$K_0$ contains no nonzero isotropic vector for $q_*$.}
\emph{Proof}. Suppose to the contrary that some $u \in K_0 \setminus \{0\}$ satisfies $q_*(u) = 0$. Then for every $z \in \mathbb{F}_5^d$, along the isotropic line $z + tu$ we have $\tilde{B}(z + tu) = \tilde{B}(z)$, constant in $t$, and $\deg_t \tilde{C}(z + tu) \le 3$. By Lemma 3.6(1c), $t \mapsto \tilde{C}(z + tu)$ is also constant. In particular, the difference polynomial $D_u(z) := \tilde{C}(z + u) - \tilde{C}(z)$ vanishes everywhere on $\mathbb{F}_5^d$. We use $q_*(u) = 0$ to expand $D_u(z)$ directly. Since $q_*(z + u) = q_*(z) + 2 M_{q_*}(z, u)$, we have
\[
-\lambda'\big(q_*(z + u)^2 - q_*(z)^2\big) = -4\lambda' q_*(z) M_{q_*}(z, u) - 4\lambda' M_{q_*}(z, u)^2,
\]
while $\deg R \le 3$ ensures that the difference $R(z + u) - R(z)$ of the lower-order terms has total degree at most $2$. Thus $D_u(z)$ is a polynomial of total degree $\le 3 < 5$ whose homogeneous cubic part is precisely $-4\lambda' q_*(z) M_{q_*}(z, u)$. Lemma 3.1(1a) gives the polynomial identity $D_u(z) \equiv 0$. Taking its homogeneous cubic part gives
\[
-4\lambda' q_*(z) M_{q_*}(z, u) \equiv 0.
\]
Since $4\lambda' \in \mathbb{F}_5^\times$ and $q_* \not\equiv 0$, the absence of zero divisors in the polynomial ring forces $M_{q_*}(z, u) \equiv 0$. The nondegeneracy of $q_*$ now gives $u = 0$, a contradiction. $\square$

By the key claim, $q_*|_{K_0}$ is an anisotropic quadratic form over $\mathbb{F}_5$. Hence $\dim K_0 = d - s \le 2$, since otherwise Warning's theorem would imply isotropy. This immediately rules out possibility 1 ($\dim K_0 = d \ge 3$) as well as $d = 4, s = 1$ ($\dim K_0 = 3$).

Next, in possibilities 2 ($d = 3, s = 1, \tilde{c} = 0$) and 4 ($s = 2, \tilde{c} = 0$), on the affine subspace $z_0 + K_0$ ($\dim K_0 = d - s \ge 1$) we have $\tilde{B}(z_0 + k) \equiv 0$. Applying the table of admissible values in Lemma 3.6(1a) pointwise (without requiring $\tilde{C}$ to have total degree $\le 3$) gives $\tilde{C}(z_0 + k) = 0$ for every $k \in K_0$. Expanding, we obtain $\tilde{C}(z_0 + k) = -\lambda'(q_*|_{K_0}(k))^2 + (\text{a polynomial in } k \text{ of degree } \le 3 \text{ in total})$. This polynomial has total degree $\le 4 < 5$ and vanishes everywhere on $K_0$, so it is identically zero by Lemma 3.1(1a). Taking its homogeneous part of degree four gives $q_*|_{K_0} \equiv 0$, contradicting the anisotropy of $q_*|_{K_0}$ since $\dim K_0 \ge 1$.

This leaves only possibility 3 with $d = 3, s = 1$ (Subcase 2d). Then $\dim K_0 = 2$, and $q_*|_{K_0}$ is an anisotropic binary quadratic form over $\mathbb{F}_5$. Choose an orthogonal basis of $K_0$ with coordinates $(x, y) \in \mathbb{F}_5^2$ in which $q_*|_{K_0}(x, y) = \mu_0(x^2 - \nu y^2)$, where $\mu_0 \in \mathbb{F}_5^\times$ and $\nu \in \{2, 3\}$ is a nonsquare. On the affine plane $z_0 + K_0$ we have $\tilde{B}(z_0 + k) \equiv \tilde{c} \in \mathbb{F}_5^\times$. Applying the table of admissible values in Lemma 3.6(1a) pointwise (without requiring $\tilde{C}$ to have total degree $\le 3$), we find that there exists $c_0 \in \{1, 2\}$ such that the polynomial
\[
P(x, y) := \tilde{C}\big(z_0 + k(x, y)\big) = -\lambda' \mu_0^2 (x^2 - \nu y^2)^2 + \tilde{R}(x, y) \qquad (\deg \tilde{R} \le 3)
\]
satisfies, at every $(x, y) \in \mathbb{F}_5^2$, the equation $P(x, y)^2 = c_0^2$. Taking $\lambda'' := \lambda' \mu_0^2 \in \mathbb{F}_5^\times$, we obtain a direct contradiction to Lemma 3.6(2).

All cases lead to a contradiction. This completes the proof of Theorem 4.1. $\square$

\Needspace{6\baselineskip}
\Heading{5. Hensel lifting in two variables and proof of the main theorem}

To make the lifting and back-substitution steps in the proof of the main theorem self-contained, we give a short proof of Hensel's lemma for two equations by Newton iteration.

\Needspace{4\baselineskip}\textbf{Lemma 5.1 (Hensel lifting for two equations over $\mathbb{Z}_5$).}\quad{}Let $F^*, G^* \in \mathbb{Z}_5[x_1, \dots, x_{14}]$ be arbitrary integral polynomials and put $(f, g) := (F^*, G^*) \bmod 5$. Suppose that $\bar{x} \in \mathbb{F}_5^{14} \setminus \{0\}$ satisfies $f(\bar{x}) = g(\bar{x}) = 0$ and that the Jacobian matrix $\binom{\nabla f(\bar{x})}{\nabla g(\bar{x})}$ has rank $2$. Then there is a vector $\hat{x} \in \mathbb{Z}_5^{14}$ such that $\hat{x} \equiv \bar{x} \pmod 5$ (in particular, $\hat{x} \ne 0$) and $F^*(\hat{x}) = G^*(\hat{x}) = 0$.

\textbf{Proof.}\quad{}Lift each coordinate of $\bar{x}$ arbitrarily to $\mathbb{Z}_5$ to obtain $x^{(0)} \in \mathbb{Z}_5^{14}$. Since the Jacobian at $\bar{x}$ modulo $5$ has rank $2$, we may permute the variables so that the submatrix $J_2(x^{(0)}) := \frac{\partial(F^*, G^*)}{\partial(x_1, x_2)}(x^{(0)}) \in M_2(\mathbb{Z}_5)$ formed by the first two columns satisfies $\det J_2(x^{(0)}) \in \mathbb{Z}_5^\times$. Thus $J_2(x^{(0)}) \in \mathrm{GL}_2(\mathbb{Z}_5)$. Fix the last $12$ coordinates at $x_j = x^{(0)}_j$ ($3 \le j \le 14$) and define the polynomial map $\Phi : \mathbb{Z}_5^2 \to \mathbb{Z}_5^2$ by
\[
\Phi(u_1, u_2) := \big(F^*(u_1, u_2, x^{(0)}_3, \dots, x^{(0)}_{14}),\ G^*(u_1, u_2, x^{(0)}_3, \dots, x^{(0)}_{14})\big)^T,
\]
and write $J_\Phi(u)$ for its Jacobian matrix and set $u^{(0)} := (x^{(0)}_1, x^{(0)}_2)^T \in \mathbb{Z}_5^2$. Then $\Phi(u^{(0)}) \equiv 0 \pmod 5$ and $J_\Phi(u^{(0)}) \in \mathrm{GL}_2(\mathbb{Z}_5)$.

We construct a sequence $\{u^{(k)}\}_{k=0}^\infty \subset \mathbb{Z}_5^2$ inductively so that $u^{(k)} \equiv u^{(0)} \pmod 5$ and $\Phi(u^{(k)}) \equiv 0 \pmod{5^{2^k}}$. These conditions hold for $k = 0$. Given $u^{(k)}$, the congruence $u^{(k)} \equiv u^{(0)} \pmod 5$ implies $\det J_\Phi(u^{(k)}) \equiv \det J_\Phi(u^{(0)}) \not\equiv 0 \pmod 5$, so $J_\Phi(u^{(k)})^{-1} \in M_2(\mathbb{Z}_5)$. Put
\[
u^{(k+1)} := u^{(k)} - J_\Phi(u^{(k)})^{-1}\Phi(u^{(k)}) \in \mathbb{Z}_5^2.
\]
Then $\delta_k := u^{(k+1)} - u^{(k)} \equiv 0 \pmod{5^{2^k}}$, whence $u^{(k+1)} \equiv u^{(k)} \equiv u^{(0)} \pmod 5$. In the Taylor expansion of the integral polynomial map $\Phi$, every term of the remainder after the linear part has coefficient in $\mathbb{Z}_5$ and contains a product of at least two components of $\delta_k$. It follows that
\[
\Phi(u^{(k+1)}) \equiv \Phi(u^{(k)}) + J_\Phi(u^{(k)})\delta_k = 0 \pmod{5^{2^{k+1}}}.
\]
Thus $\{u^{(k)}\}$ is a Cauchy sequence in the complete ring $\mathbb{Z}_5^2$ and converges to a unique limit $\hat{u} = (\hat{u}_1, \hat{u}_2)^T \in \mathbb{Z}_5^2$ satisfying $\hat{u} \equiv u^{(0)} \pmod 5$ and $\Phi(\hat{u}) = 0$. Put $\hat{x} := (\hat{u}_1, \hat{u}_2, x^{(0)}_3, \dots, x^{(0)}_{14}) \in \mathbb{Z}_5^{14}$. Then $\hat{x} \equiv \bar{x} \not\equiv 0 \pmod 5$ (so $\hat{x} \ne 0$) and $F^*(\hat{x}) = G^*(\hat{x}) = 0$.\,$\square$

\Needspace{4\baselineskip}\textbf{Proof of Theorem 1.1 (Main theorem).}\quad{}Let $n \ge 14$ and let $Q, C \in \mathbb{Q}_5[X_1, \dots, X_n]$ be a quadratic and a cubic form, respectively.

\entry{1.5}{1.}{\textbf{Restriction to fourteen variables.} Set $X_{15} = \dots = X_n = 0$ and write $Q_0(X_1, \dots, X_{14}) := Q(X_1, \dots, X_{14}, 0, \dots, 0)$ and $C_0(X_1, \dots, X_{14}) := C(X_1, \dots, X_{14}, 0, \dots, 0)$. Given a nonzero common zero of $(Q_0, C_0)$ in $\mathbb{Q}_5^{14}$, appending $n - 14$ zero coordinates gives a nonzero common zero of $(Q, C)$ in $\mathbb{Q}_5^n$.}
\entry{1.5}{2.}{\textbf{Reduction to nonzero integral forms.} Suppose for a contradiction that $(C_0, Q_0)$ has only the trivial zero in $\mathbb{Q}_5^{14}$. If $Q_0 \equiv 0$, then by the theorem on cubic forms in ten variables ($14 \ge 10$), $C_0$ has a nontrivial zero, a contradiction. If $C_0 \equiv 0$, the theorem on quadratic forms in five variables ($14 \ge 5$) gives a nontrivial zero of $Q_0$, again a contradiction. Multiply $C_0, Q_0$ separately by suitable nonnegative integral powers of $5$ to clear denominators. The resulting integral system $(F, G) \in \mathbb{Z}_5[x_1, \dots, x_{14}]^2$ also has only the trivial zero in $\mathbb{Q}_5^{14}$.}
\entry{1.5}{3.}{\textbf{Minimization in finitely many steps.} Fix the weights $(\alpha, \beta) = \left(\frac{19}{6}, \frac{9}{4}\right) \in P_{14}$. By Theorem~2.3, $(F, G)$ cannot be $(\alpha, \beta)$-bottomless. Starting from $(F^{(0)}, G^{(0)}) := (F, G)$, every $(\alpha, \beta)$-reduction process continued as long as a further reduction is possible must therefore terminate after finitely many steps, say $N \ge 0$, at an $(\alpha, \beta)$-reduced integral representative $(F^*, G^*) = (F^{(N)}, G^{(N)}) \in \mathbb{Z}_5[x_1, \dots, x_{14}]^2$. Step $m$ ($1 \le m \le N$) uses a nonsingular integral matrix $\tau_m \in M_{14}(\mathbb{Z}_5) \cap \mathrm{GL}_{14}(\mathbb{Q}_5)$, integral exponents $c_{1,m}, c_{2,m} \in \mathbb{Z}_{\ge 0}$ and a linear form $L_m \in \mathbb{Q}_5[x]$.}
\entry{1.5}{4.}{\textbf{A nonsingular zero modulo $5$ and its Hensel lift.} Put $(f, g) := (F^*, G^*) \bmod 5$. By Proposition~2.4, $(f, g)$ satisfies the height bounds (2.10). By Theorem~4.1, $(f, g)$ has a common zero of Jacobian rank $2$ over $\mathbb{F}_5$, say $\bar{x} \in \mathbb{F}_5^{14} \setminus \{0\}$. Whatever the higher digits of the coefficients of $(F^*, G^*)$ (the terms divisible by $5$), Lemma~5.1 lifts $\bar{x}$ to a solution of $F^*(\hat{x}) = G^*(\hat{x}) = 0$ given by a nonzero integral vector $\hat{x} \in \mathbb{Z}_5^{14} \setminus \{0\}$.}
\entry{1.5}{5.}{\textbf{Invertible back-substitution.} As in Section~2.2, we retrace the $N$ reduction steps. The vector $y^* := \tau_1 \tau_2 \cdots \tau_N \hat{x} \in \mathbb{Q}_5^{14} \setminus \{0\}$ is nonzero because each $\tau_m \in \mathrm{GL}_{14}(\mathbb{Q}_5)$ is invertible. It satisfies $F(y^*) = G(y^*) = 0$ and hence $Q_0(y^*) = C_0(y^*) = 0$, a contradiction. Thus $(Q, C)$ has a nontrivial common zero in $\mathbb{Q}_5^n$.\,$\square$}

\clearpage
\Needspace{6\baselineskip}
\Heading{References}
\small\raggedright

\entry{2.4}{\hypertarget{ref1}{[1]}}{E. Artin, \emph{The Collected Papers of Emil Artin} (S. Lang and J. T. Tate, eds.), Addison-Wesley, London, 1965 (Preface, p. x).}

\entry{2.4}{\hypertarget{ref2}{[2]}}{V. B. Dem'yanov, On cubic forms in discretely normed fields, \emph{Dokl. Akad. Nauk SSSR (N.S.)} \textbf{74} (1950), 889--891.}

\entry{2.4}{\hypertarget{ref3}{[3]}}{J. H. Dumke, \emph{Diophantine Equations in Many Variables}, PhD thesis, Georg-August-Universit\"at G\"ottingen, 2014 (Theorem~2 in the introduction, printed p.~3, PDF p.~10, proof in Chapter~4).}

\entry{2.4}{\hypertarget{ref4}{[4]}}{H. Hasse, Darstellbarkeit von Zahlen durch quadratische Formen in einem beliebigen algebraischen Zahlk\"orper, \emph{J. Reine Angew. Math.} \textbf{153} (1924), 113--130.}

\entry{2.4}{\hypertarget{ref5}{[5]}}{D. J. Lewis, Cubic homogeneous polynomials over $p$-adic number fields, \emph{Ann. of Math. (2)} \textbf{56} (1952), 473--478.}

\entry{2.4}{\hypertarget{ref6}{[6]}}{D. J. Lewis and S. E. Schuur, Varieties of small degree over finite fields, \emph{J. Reine Angew. Math.} \textbf{262/263} (1973), 293--306, doi:\href{https://doi.org/10.1515/crll.1973.262-263.293}{10.1515/crll.1973.262-263.293} (Theorem 3, p. 299).}

\entry{2.4}{\hypertarget{ref7}{[7]}}{W. M. Schmidt, \emph{Equations over Finite Fields: An Elementary Approach}, Lecture Notes in Mathematics, Vol. 536, Springer-Verlag, Berlin, 1976 (for Warning's bound see Theorem 1E, p.~137).}

\entry{2.4}{\hypertarget{ref8}{[8]}}{W. M. Schmidt, Simultaneous $p$-adic zeros of quadratic forms, \emph{Monatsh. Math.} \textbf{90} (1980), no. 1, 45--65.}

\entry{2.4}{\hypertarget{ref9}{[9]}}{T. A. Springer, Some properties of cubic forms over fields with a discrete valuation, \emph{Nederl. Akad. Wetensch. Proc. Ser. A} \textbf{58} (= \emph{Indag. Math.} \textbf{17}) (1955), 512--516.}

\entry{2.4}{\hypertarget{ref10}{[10]}}{The Stacks Project Authors, \emph{The Stacks Project}, \href{https://stacks.math.columbia.edu}{https://stacks.math.columbia.edu} (for the genus formula for smooth plane curves see \S53.9, tag 0BYA).}

\entry{2.4}{\hypertarget{ref11}{[11]}}{G. Terjanian, Un contre-exemple \`a une conjecture d'Artin, \emph{C. R. Acad. Sci. Paris} \textbf{262} (1966), A612.}

\entry{2.4}{\hypertarget{ref12}{[12]}}{E. Warning, Bemerkung zur vorstehenden Arbeit von Herrn Chevalley, \emph{Abh. Math. Sem. Univ. Hamburg} \textbf{11} (1935), 76--83.}

\entry{2.4}{\hypertarget{ref13}{[13]}}{A. Weil, \emph{Sur les courbes alg\'ebriques et les vari\'et\'es qui s'en d\'eduisent}, Actualit\'es Sci. Ind., no. 1041, Hermann, Paris, 1948.}

\entry{2.4}{\hypertarget{ref14}{[14]}}{J. Zahid, Zeros of $p$-adic forms, \emph{J. Number Theory} \textbf{129} (2009), 2439--2456, doi:\href{https://doi.org/10.1016/j.jnt.2009.04.004}{10.1016/j.jnt.2009.04.004} (see eq.~(5) on p.~2441).}

\entry{2.4}{\hypertarget{ref15}{[15]}}{J. Zahid, Simultaneous zeros of a cubic and quadratic form, \emph{J. London Math. Soc. (2)} \textbf{84} (2011), no. 3, 612--630, doi:\href{https://doi.org/10.1112/jlms/jdr018}{10.1112/jlms/jdr018}, preprint arXiv:1001.1055v1 (2010).}

\par\normalfont\medskip\begingroup\small\noindent\textbf{Contribution and verification.} Siyuan Li organized the project and maintains its public materials. A Gemini 4 Neon agent developed the proof. GPT-6.3 Astra assisted with internal review. The result is supported by a written proof without a Lean formalization. AI also assisted with preparation of this edition. Codex agents translated the manuscript into English. The text is primarily AI-generated. Review to date was internal. No independent human verification of the proof is claimed. No priority claim is made.\par\noindent\href{https://github.com/SatoriYoukai/quadratic-cubic-p-ge-5/tree/3e31f90d59bfeb649c6a36dfff128a43b8982c3f}{Public project materials, revision \texttt{3e31f90d59}.}\par\endgroup
\end{document}